\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\renewcommand{\needspace}[1]{\Needspace*{#1}}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\AtEndDocument{\enlargethispage{4\baselineskip}}
\begin{document}

\title[The Mandelbrot set is locally connected]{The Mandelbrot set is locally connected}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{\href{mailto:manvirjaswal@icloud.com}{manvirjaswal@icloud.com}}
\urladdr{\url{https://manvirjaswal.github.io}}
\date{December 22, 2026}
\subjclass[2020]{Primary 37F46; Secondary 37F25}
\keywords{Mandelbrot set, local connectivity, hyperbolic components, renormalization, Lebesgue measure}
\hypersetup{pdftitle={The Mandelbrot set is locally connected},pdfauthor={Manvir Jaswal},pdfkeywords={Mandelbrot set, local connectivity, hyperbolic components, renormalization, Lebesgue measure}}

\dedicatory{The following point is of purely local interest.\kern-\fontcharwd\font`\.\pdfliteral{q 0.0174926313 0 0 0.0174926313 1.240142784 0.195557184 cm 1 g 0 0 33 33 re f 0 g 4 28 7 1 re 13 28 2 1 re 16 28 1 1 re 18 28 2 1 re 22 28 7 1 re 4 27 1 1 re 10 27 1 1 re 12 27 1 1 re 15 27 1 1 re 18 27 2 1 re 22 27 1 1 re 28 27 1 1 re 4 26 1 1 re 6 26 3 1 re 10 26 1 1 re 12 26 5 1 re 19 26 1 1 re 22 26 1 1 re 24 26 3 1 re 28 26 1 1 re 4 25 1 1 re 6 25 3 1 re 10 25 1 1 re 13 25 3 1 re 17 25 2 1 re 22 25 1 1 re 24 25 3 1 re 28 25 1 1 re 4 24 1 1 re 6 24 3 1 re 10 24 1 1 re 12 24 1 1 re 16 24 2 1 re 19 24 1 1 re 22 24 1 1 re 24 24 3 1 re 28 24 1 1 re 4 23 1 1 re 10 23 1 1 re 12 23 2 1 re 16 23 5 1 re 22 23 1 1 re 28 23 1 1 re 4 22 7 1 re 12 22 1 1 re 14 22 1 1 re 16 22 1 1 re 18 22 1 1 re 20 22 1 1 re 22 22 7 1 re 12 21 2 1 re 15 21 1 1 re 18 21 2 1 re 4 20 2 1 re 7 20 1 1 re 10 20 2 1 re 14 20 2 1 re 17 20 2 1 re 20 20 1 1 re 22 20 3 1 re 26 20 2 1 re 5 19 1 1 re 7 19 1 1 re 14 19 5 1 re 20 19 3 1 re 28 19 1 1 re 7 18 4 1 re 12 18 3 1 re 21 18 1 1 re 24 18 1 1 re 27 18 2 1 re 4 17 4 1 re 9 17 1 1 re 11 17 1 1 re 15 17 1 1 re 17 17 1 1 re 21 17 3 1 re 4 16 1 1 re 6 16 2 1 re 9 16 2 1 re 12 16 1 1 re 16 16 3 1 re 20 16 4 1 re 25 16 1 1 re 27 16 2 1 re 7 15 1 1 re 9 15 1 1 re 11 15 2 1 re 14 15 1 1 re 16 15 1 1 re 18 15 1 1 re 22 15 2 1 re 25 15 2 1 re 28 15 1 1 re 4 14 1 1 re 7 14 1 1 re 9 14 2 1 re 12 14 5 1 re 18 14 1 1 re 20 14 1 1 re 22 14 3 1 re 26 14 1 1 re 28 14 1 1 re 5 13 2 1 re 8 13 1 1 re 12 13 1 1 re 15 13 1 1 re 17 13 1 1 re 20 13 1 1 re 24 13 1 1 re 27 13 1 1 re 4 12 4 1 re 10 12 3 1 re 14 12 2 1 re 19 12 8 1 re 12 11 1 1 re 14 11 1 1 re 16 11 2 1 re 19 11 2 1 re 24 11 2 1 re 28 11 1 1 re 4 10 7 1 re 12 10 3 1 re 17 10 1 1 re 19 10 2 1 re 22 10 1 1 re 24 10 2 1 re 27 10 2 1 re 4 9 1 1 re 10 9 1 1 re 13 9 1 1 re 16 9 1 1 re 18 9 3 1 re 24 9 4 1 re 4 8 1 1 re 6 8 3 1 re 10 8 1 1 re 14 8 4 1 re 20 8 6 1 re 4 7 1 1 re 6 7 3 1 re 10 7 1 1 re 12 7 3 1 re 16 7 1 1 re 18 7 1 1 re 23 7 4 1 re 4 6 1 1 re 6 6 3 1 re 10 6 1 1 re 17 6 3 1 re 21 6 1 1 re 23 6 2 1 re 26 6 1 1 re 28 6 1 1 re 4 5 1 1 re 10 5 1 1 re 12 5 1 1 re 15 5 3 1 re 20 5 2 1 re 25 5 1 1 re 4 4 7 1 re 12 4 3 1 re 19 4 2 1 re 22 4 2 1 re 27 4 2 1 re f Q}\kern\fontcharwd\font`\.}

\begin{abstract}
We prove that the Mandelbrot set is locally connected, as Douady and Hubbard conjectured, and that its boundary has zero area. It follows that the hyperbolic polynomials are dense among the quadratic ones, which is Fatou's conjecture for this family, and that $z^2+c$ is hyperbolic for almost every $c$. Yoccoz proved local connectivity at the parameters in finitely many small copies of the Mandelbrot set, and Dudko and Lyubich at those in infinitely many with bounded ratios of successive periods. Our papers on primitive copies and on satellite nests prove it at all the others, where infinitely many copies are primitive, or all are satellite from some copy on and the ratios are unbounded. Here we prove that hyperbolic components contain disks of definite relative size at arbitrarily small scales about every parameter in infinitely many copies. With a theorem of Shishikura on the other parameters, this gives zero area. If the ratios of successive periods are bounded, there are such disks at every small scale, and for each bound these parameters form a set of Hausdorff dimension less than two.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

In 1920 Fatou wrote that probably, though he had not gone into the question, every rational map whose coefficients satisfy no special relation has an iterate that expands on its Julia set~\cite[p.~73]{Fat20}. Maps with such an iterate are now called hyperbolic, and the statement that they are dense is known as Fatou's conjecture~\cite[\S4.1]{McM94}. For the polynomials $f_c(z)=z^2+c$, let $M$ be the Mandelbrot set, the set of parameters $c\in\mathbb C$ for which the orbit of $0$ under $f_c$ is bounded, and $M'$ the set of $c$ for which $f_c$ has an attracting cycle.

Douady and Hubbard proved that $M$ is connected~\cite[Expos\'e~VIII]{DH84}. In the first part of their Orsay notes, of 1984, they wrote, in our translation~\cite[Expos\'e~I, first page]{DH84}:
\begin{quote}
\interlinepenalty=10000
The two main conjectures are the following:\\*
(MLC) The set $M$ is locally connected.\\*
(HG2) The interior of $M$ is $M'$.\\*
Failing a proof of either, we intend to show that (MLC)~$\Rightarrow$~(HG2).
\end{quote}
They did so in the second part, of 1985~\cite[Expos\'e~XXII, \S4]{DH84}. Conjecture (HG2) is Fatou's conjecture for quadratic polynomials.

\begin{theorem}\label{thm:mlc}
The Mandelbrot set is locally connected.
\end{theorem}

Around 1990 Yoccoz proved that $M$ is locally connected at every parameter that lies in only finitely many small copies of $M$~\cite{Hub93}. It remained to show that every nest of infinitely many small copies shrinks to a point. This has been done for many kinds of nests, beginning with Lyubich~\cite{Lyu97} (\cref{sec:history} lists them), and Dudko and Lyubich have done it for every nest in which the ratios of the periods of successive copies are bounded~\cite[\S1.2, Theorem~B]{DL26}. Our papers on primitive copies~\cite{JasA} and on satellite nests with unbounded denominators~\cite{JasSat} do it for the other nests, and the second rests on our paper on nearly neutral cycles~\cite{JasNN}. These are preprints, and \cref{sec:statements} states what we use from them. This paper assembles the results and proves \cref{thm:area}.

A parameter $c$ is hyperbolic if $c\notin M$ or $f_c$ has an attracting cycle. The hyperbolic parameters in $M$ form an open set, whose components are the hyperbolic components of $M$. The multiplier of the attracting cycle maps such a component $H$ conformally onto the unit disk, and the root of $H$ is the point of $\partial H$ where the multiplier becomes $1$~\cite[Theorem~6.5]{Mil00}. The component that contains $0$ is the main cardioid. For every other component $H$ the tuning map of $H$ is a homeomorphism of $M$ into $M$ that takes the main cardioid to $H$, as announced by Douady and Hubbard~\cite[Chapter~V, \S1]{DH85} and proved in~\cite{Hai00}, \cite[\S\S10.2--10.3]{Hai98}. Its image is a small copy of $M$, with main component $H$, and the period of the copy is the period of the attracting cycles in $H$. The copy is \emph{satellite} if $H$ is attached at its root to another hyperbolic component, and \emph{primitive} otherwise.

Two small copies are disjoint or nested~\cite[\S5.1]{Lyu99}, so the small copies that contain a given $c\in M$ form a decreasing sequence $C_1\supsetneq C_2\supsetneq\cdots$, finite or infinite (\cref{lem:levels}). We call them the \emph{levels} of $c$ and write $p_j$ for the period of $C_j$, with $C_0=M$ and $p_0=1$. The parameter $c$ is \emph{infinitely renormalizable} if it has infinitely many levels, and then it is of \emph{bounded type} if its \emph{relative periods} $p_j/p_{j-1}$, the ratios of successive periods, are bounded.

That the boundary of $M$ has zero area is Conjecture~3 in~\cite[\S3]{Shi95}. We write $D(a,r)$ for the disk of radius $r$ about $a$.

\begin{theorem}\label{thm:area}
The boundary of the Mandelbrot set has zero area. Moreover, for every infinitely renormalizable parameter $c$ there are $\kappa>0$ and radii $R_i\to0$ such that each disk $D(c,R_i)$ contains a disk of radius $\kappa R_i$ that lies in a hyperbolic component of $M$. If the relative periods of such a $c$ are at most an integer $b$, then for every sufficiently small $r>0$ the disk $D(c,r)$ contains a disk of radius $\kappa_b r$ in a hyperbolic component of $M$, where $\kappa_b>0$ depends only on $b$ and the threshold may depend on $c$.
\end{theorem}

So $\partial M$ is porous~\cite[\S19.18]{LyuBook} at every infinitely renormalizable parameter, with holes in hyperbolic components, and, when the relative periods are at most $b$, at every small scale with one constant $\kappa_b$. For each $b$, the uniformity of $\kappa_b$ bounds the Hausdorff dimension of the infinitely renormalizable parameters with relative periods at most~$b$ below~$2$ (\cref{cor:dimension}).

\needspace{6\baselineskip}
Together the two theorems give the following.

\begin{corollary}[density of hyperbolicity]\label{cor:ae}
Every component of the interior of $M$ is hyperbolic, so the hyperbolic parameters are dense in $\mathbb C$; this is (HG2). Moreover, $z^2+c$ is hyperbolic for almost every $c\in\mathbb C$.
\end{corollary}

On the real line the hyperbolic parameters were shown to be dense by Lyubich and by Graczyk and \'Swi\k{a}tek~\cite{Lyu97,GS97}. In 1998 Smale put the density of hyperbolic polynomials on his list of problems for this century, noting that it ``is unsolved even for polynomials of degree~2''~\cite[Problem~11]{Sma98}. The corollary answers it in degree~$2$.

Lyubich conjectured that the infinitely renormalizable parameters form a set of zero area, noting that uniformly quasiconformal small copies would make their main hyperbolic components gaps in $\partial M$ at arbitrarily small scales about them~\cite[Conjecture~47.21 and the paragraph after it]{LyuBook}. \Cref{thm:area} proves the conjecture, as these parameters lie in $\partial M$. Lyubich proved that $M$ is locally connected at those whose levels are iterated tunings of prime copies (those in no other small copy) from a family all of whose finite compositions give copies of uniformly bounded shape (\cref{sec:boundedtype}), and that these parameters form a set of zero area~\cite[Proposition~6.4]{Lyu00}. He compares the diameter of each copy with the inner radius of its main component, which already gives, for them, the disks of \cref{thm:area} at the scales of the levels. At a Misiurewicz parameter, one for which $0$ is strictly preperiodic, there are no $\kappa$ and $R_i$ as in \cref{thm:area}, since such a parameter is a point of density of $\mathbb C\setminus M$, by a theorem of Rivera-Letelier~\cite[second corollary on p.~290]{Riv01}. By a theorem of Shishikura, $\partial M$ has Hausdorff dimension $2$~\cite{Shi98}, so its zero area does not follow from a dimension bound.

\subsection*{Consequences of local connectivity}\phantomsection\label{cor:density}
Local connectivity of $M$ was also known to imply that no $f_c$ has an invariant line field on its Julia set, that a parameter in $M$ at which all cycles are repelling is combinatorially rigid, the only one with its rational lamination, and that $M$ is homeomorphic to the pinched disk of Thurston's quadratic minor lamination. \Cref{sec:consequences} derives these statements, with references, and the answers they give to questions of Penrose on computability, of Dudko and Yampolsky and of Yoccoz.

\subsection*{The four cases}
Every $c\in M$ falls under exactly one of the following cases (\cref{fig:nests}), and in each of them one result gives the local connectivity of $M$ at $c$.
\begin{enumerate}[label=\textup{(\arabic*)},ref=\arabic*]
\item\label{case:finite} The parameter $c$ is not infinitely renormalizable. This is a theorem of \mbox{Yoccoz}~\cite{Hub93}.
\item\label{case:primitive} It is infinitely renormalizable, and infinitely many of its levels are primitive. This case is treated in our paper on primitive copies~\cite[Corollary~1.2]{JasA}.
\item\label{case:bounded} It is infinitely renormalizable with finitely many primitive levels, and the relative periods are bounded. This is a theorem of Dudko and Lyubich~\cite[Theorem~B]{DL26}.
\item\label{case:unbounded} It is infinitely renormalizable with finitely many primitive levels, and the relative periods are unbounded. This case is treated in our paper on unbounded denominators~\cite[Theorem~1.1]{JasSat}.
\end{enumerate}
In cases~\ref{case:primitive} and~\ref{case:unbounded} our papers show that the diameters of infinitely many levels of $c$ tend to $0$, so all levels shrink to $c$, as they are nested. The fiber of $c$ in the sense of Schleicher~\cite[Definitions~3.1 and~3.2]{Sch04} lies in every level~\cite[proof of Corollary~3.2]{Sch99}, \cite[Proposition~B.15]{JasA}, so it is $\{c\}$ and $M$ is locally connected at $c$~\cite[Proposition~3.5]{Sch04}. In each case an estimate made in the dynamical plane is carried to the parameter plane; in Douady's words, ``You first plow in the dynamical plane and then harvest in the parameter plane''~\cite[p.~173]{Lyu00}.

\begin{figure}[htbp]
\centering
\includegraphics{nests}
\caption{The Mandelbrot set with one parameter of each kind: (1) $c=i$, in no small copy; (2) a nest of primitive copies of periods $3,12,60,\dots$, with the relative periods $3,4,5,\dots$; (3) the period-doubling nest, in which all relative periods are $2$, which shrinks to the Feigenbaum point; (4) a satellite nest in which the periods $1,3,12,60,\dots$ have the relative periods $3,4,5,\dots$. The insets show the first levels, each in a frame with its period.}\label{fig:nests}
\end{figure}

In cases~\ref{case:bounded} and~\ref{case:unbounded} the levels are satellite from some level on. If $C_j$ is a satellite level and $H$ is the main component of $C_{j-1}$, then the main component of $C_j$ is attached to $H$ at the point of $\partial H$ where the multiplier is $e^{2\pi it_j}$ for a rational number $t_j\in(-1/2,1/2]$ with denominator $p_j/p_{j-1}$ (\cref{sec:cases}). So these two cases concern nests of satellite copies, with bounded denominators in case~\ref{case:bounded} and with unbounded denominators in case~\ref{case:unbounded}.

The four results fit together: our papers are stated for the levels of $c$, and Dudko and Lyubich's theorem for the periods of all renormalizations of $f_c$. A satellite level gives no renormalization at its root; by \cref{lem:rootcycle} the parameter $c$ is the root of none of its levels, and \cref{lem:type} shows that the two sets of periods agree.

\subsection*{Primitive copies}
The a~priori bounds of Kahn, of Kahn and Lyubich and of Kahn, Kapiamba and Lyubich need a condition on the combinatorics of the renormalizations (\cref{sec:history}). Let $F\colon U'\to U$ be a quadratic-like map with connected filled Julia set $K$, primitively renormalizable with period $p\ge2$, and let $RF$ be its canonical renormalization in the sense of Kahn. Kahn proved that the width $W(F)=1/\operatorname{mod}(U\setminus K)$ satisfies $W(F)\ge\epsilon p\,W(RF)$, with an absolute $\epsilon>0$, when $W(RF)$ exceeds a threshold that depends on $p$~\cite[Theorem~8.2]{Kah06}. Our paper on primitive copies proves that every such $F$ satisfies
\[
W(F)\ge c_0p\,W(RF)-p
\]
with an absolute constant $c_0>0$~\cite[Theorem~1.4]{JasA}, so $W(F)\ge(c_0p/2)\,W(RF)$ above the threshold $W(RF)\ge2/c_0$, which does not depend on the period. Kahn's threshold depends on $p$ because his pullback, by the iterate of order $8p$, has degree $2^{8p}$, and his errors grow with $p$~\cite[\S\S6 and~7.3]{Kah06}. Our paper bounds the degree by $2^8$ on every component of the preimage of the $p$ small filled Julia sets, as in $8p$ steps its orbit passes the one that contains the critical point at most eight times, and adapts the walks of Kahn, Kapiamba and Lyubich~\cite{KKL26} to one starting component at a time, which keeps the total error linear in $p$. Neither $c_0$ nor the threshold depends on the combinatorics of the renormalization, so no condition on it is needed. With this inequality, that paper proves a~priori bounds with one constant at the primitive levels of every infinitely renormalizable $f_c$~\cite[Theorem~1.3]{JasA}. It applies the inequality each time to $f_c$ itself at the full period $p_j$ of a primitive level $C_j$, never from one level to the next, and as the loss is linear in the period, this bounds the width of the canonical renormalization of period $p_j$ by an absolute constant, whatever copies lie above $C_j$~\cite[\S5]{JasA}. That paper also puts every primitive copy within an absolute constant times $s_H$ of its center, $s_H$ being the conformal radius of its main component $H$ there~\cite[Theorem~1.1 and Corollary~1.2]{JasA}. As $s_H\to0$ along distinct components (\cref{sec:area}), infinitely many primitive levels of $c$ shrink to $c$.

\subsection*{Satellite nests}
Dudko and Lyubich's proof in case~\ref{case:bounded} rests on a~priori bounds, which do not exist at unbounded denominators: for a renormalization that belongs to a satellite copy with denominator $s$, the modulus of $U'\setminus K$ is less than $2\pi/\log(4(s+1))$ for every quadratic-like restriction $U'\to U$ of it, where $K$ is its filled Julia set~\cite[Main Theorem]{BLOT23}.
The same bound holds for $U\setminus\overline{U'}$ by Gr\"otzsch's inequality, since the degree-two covering gives $\operatorname{mod}(U\setminus K)=2\operatorname{mod}(U'\setminus K)$. Earlier, the copies of such nests were shown to shrink under conditions on the rotation numbers, by Levin, by Cheraghi and Shishikura and by Redkin (\cref{sec:history}).

In case~\ref{case:unbounded}, first suppose that all levels are satellite. For a level $C_j$ let $H$ be the main component of $C_{j-1}$, $n=p_{j-1}$ its period, $s_H$ its conformal radius at its center and $\mu$ the multiplier of its attracting cycle, continued holomorphically to a neighborhood of $C_j$. The Pommerenke--Levin--Yoccoz inequality says that $|\log\mu-2\pi it_j|\le2n\log2/q_j$ for a suitable value of the logarithm~\cite{Pom86,Lev91,Hub93,Pet93}, where $q_j=p_j/p_{j-1}$, and so it loses the factor $n$, which can be much larger than $q_j$. In the nest of \cref{fig:nests}(4), at the level of period $360$, $n=60$ and $q_j=6$, and the bound is $20\log2\approx13.9$. Our paper on unbounded denominators replaces $n$ by one plus the infimum $\mathcal L$ of the lengths of the loops that separate the small filled Julia set $\mathcal K$ of $f_c^n$ at $c$ from the other critical values of $f_c^n$, in the hyperbolic metric of the plane without $\mathcal K$ and these points, and when this does not suffice it uses as a barrier a parameter ray that lands at the root of another satellite copy of $C_{j-1}$, the sibling of $C_j$. In the form of Pommerenke and Levin the bound comes from the derivative of the circle map that the polynomial induces outside its filled Julia set~\cite[Theorems~1 and~3(a)]{Lev91}, which is $2^n$ for $f_c^n$, as $f_c^n$ multiplies external angles by $2^n$. Seen from outside $\mathcal K$, $f_c^n$ induces instead a circle map of degree two, and our paper bounds the logarithm of the modulus of the derivative of this map by a constant times $1+\mathcal L$. For $c\in C_j$ other than the root it shows that
\[
|\mu-e^{2\pi it_j}|\le\exp\Bigl(\frac{C(1+\mathcal L)}{q_j}\Bigr)-1
\]
with an absolute constant $C$~\cite[(1.1)]{JasSat}.

The length $\mathcal L$ can be controlled where the moduli of the renormalizations cannot: for $j\ge2$ and large $q$, at the center of $H$ an area argument in the complement of the critical cycle gives a loop, and quasiconformal motions carry it to the parameters near the root of $C_j$, where $\mathcal L$ is at most a power of $e^{\sqrt{\log(10q)}}+1/|t_j|$, with $q$ the largest denominator up to $C_j$~\cite[\S1 and Proposition~12.1]{JasSat}.

Let $q=q_j$ with $j\ge2$ be a \emph{record}, a denominator that exceeds all earlier ones, and let it be large. Then $C_j$ lies in the closed disk of radius $s_H$ about the root of $C_j$ (\cref{thm:records} and the proof of \cref{prop:unbounded}). The inequality at the level of $C_j$ gives this unless $t_j$ is close to~$0$; then a second form of the inequality, with the length one level earlier in place of $\mathcal L$ at the cost of a factor $q_{j-1}$, gives it if $q_{j-1}$ is less than a small power of~$q$, and otherwise the ray of the sibling bounds the diameter of $C_j$~\cite[Theorems~1.2 and~1.3]{JasSat}. Since there are infinitely many records, the levels shrink to $c$, by tuning also when $c$ has primitive levels, and $M$ is locally connected at $c$~\cite[Theorem~1.1]{JasSat}.

\subsection*{The area of the boundary}
\begin{figure}[tbp]
\centering
\includegraphics{figures/disks}
\caption{Disks in hyperbolic components about the parameters (2), (3), (4) of \cref{fig:nests}, at the scales of three of their levels. In each panel $H$ is the main component of a level, labeled with its period: of the level itself in rows (2) and (3), and of the level before a record in row (4). The dot is $c$, the dark disk is $D(c_H,s_H/4)\subset H$, and the dashed circle is the boundary of $D(c,R)$ with $R=|c-c_H|+s_H/4$, the smallest disk about $c$ that contains the dark disk. The ratio $s_H/(4R)$, the relative size $\kappa$ of \cref{thm:area} at the scale $R$, is $0.109$, $0.150$, $0.080$ in row (2), $0.135$, $0.140$, $0.142$ in row (3) and $0.198$, $0.202$, $0.203$ in row (4). Row (3) is at the Feigenbaum point, a parameter of \cref{prop:bounded}, whose proof finds its disks in another way. Each panel is a computed picture of the window of the parameter plane centered at $c$ with half-height $1.1R$. For $c$ we take the center of its level of period $20160$, $8192$ and $20160$ in the three rows, near $-1.758713+0.019052i$, $-1.401155$ and $-0.027047+0.735811i$.}\label{fig:disks}
\end{figure}
The parameters in $\partial M$ that are not infinitely renormalizable form a set of zero area by a theorem of Shishikura~\cite[\S3, Theorem~4]{Shi95}, proved in~\cite[Theorem~F and Appendix~B]{AM05}. At an infinitely renormalizable $c\in\partial M$ the disks of \cref{thm:area} lie in hyperbolic components, which do not meet $\partial M$, so $c$ is not a point of density of $\partial M$, and the Lebesgue density theorem does the rest.

For a hyperbolic component $H$ with center $c_H$, Koebe's quarter theorem gives $D(c_H,s_H/4)\subset H$. The parameters of case~\ref{case:primitive} already form a set of zero area by our paper on primitive copies~\cite[Corollary~1.2]{JasA}; what this paper adds there is the disks of \cref{thm:area}, from its comparison of sizes~\cite[Theorem~1.1]{JasA}. If all levels of $c$ are satellite, every level at a large record also lies within an absolute constant times $s_H$ of $c_H$, now with $H$ the main component of the level before it (\cref{fig:disks}), as satellite components are uniformly round about their centers. If $c$ has primitive levels before the satellite ones, a quasiconformal extension of the tuning map of the last of them carries the disks found for the untuned parameter to quasidisks near $c$, which by quasisymmetry contain round disks of definite relative size, and $\kappa$ depends on the extension. In case~\ref{case:bounded} the renormalizations of $f_c$ have a~priori bounds that from some level on depend only on a bound for the relative periods~\cite[Theorem~A]{DL26}. With these bounds the renormalization operator is uniformly hyperbolic by a theorem of Lyubich~\cite[Theorem~8.4]{Lyu99}, as Dudko and Lyubich state~\cite[Theorem~C]{DL26}, and Lim remarks that this implies that the parameters of bounded type form a set of zero area~\cite[\S1.5, p.~8]{Lim26}. We write out a proof, which gives the disks at every small scale. In each unstable disk of the operator we find a disk of maps with an attracting cycle, of a relative size that a finite cover of the horseshoe makes uniform. The inverse branches of the operator carry it to small scales, losing a bounded factor from one scale to the next. Lyubich's uniform bound for the dilatation of the straightening on the local unstable manifolds~\cite[Theorem~8.8(iv)]{Lyu99} takes it to the parameter plane with a constant that depends only on the bound for the relative periods. The maps with an attracting cycle come from the centers of the levels, which shrink to $c$~\cite[\S1.2]{DL26}.
\section{The levels and the four cases}\label{sec:cases}

We use the small copies of $M$ and the tuning maps of Douady and Hubbard~\cite[Theorem~8.2]{Mil00}. A small copy of $M$ is the image $\tau(M)\ne M$ of the tuning map $\tau$ of a hyperbolic component of period $p>1$. This map is the homeomorphism of $M$ onto $\tau(M)$ whose inverse, off the root, straightens the simple renormalization of period $p$~\cite[(5.2)]{Lyu99}. The copy has the period $p$, the center $\tau(0)$ and the root $\tau(1/4)$~\cite[\S5.1]{Lyu99}. A renormalization of $f_c$ of period $p$, with central small filled Julia set $K$, is \emph{simple} if the sets $f_c^i(K)$, $0\le i<p$, are pairwise disjoint except perhaps for touching at their $\beta$-fixed points~\cite[\S7.3]{McM94}. Here the $\beta$-fixed point of $K$ is the fixed point of $f_c^p$ in $K$ that a hybrid equivalence takes to the landing point of the external ray of angle $0$ of the quadratic polynomial, and that of $f_c^i(K)$ is its image under $f_c^i$. A small copy is \emph{prime} if no small copy lies strictly between it and $M$; it is called maximal in~\cite[\S5.1]{Lyu99}. We use three facts.
\begin{enumerate}[label=\textup{(\Alph*)},ref=\Alph*]
\item\label{fact:words} Two small copies are disjoint or nested, and every small copy is $\tau_1\circ\cdots\circ\tau_n(M)$ for a unique finite sequence $\tau_1,\dots,\tau_n$ of tuning maps of prime small copies~\cite[\S5.1, (5.1)]{Lyu99}, its \emph{word}, whose terms are its \emph{letters}; a letter is primitive or satellite as its copy is.
\item\label{fact:satellite} The copies of the satellites of the main cardioid are the satellite prime copies~\cite[\S5.1]{Lyu99}, and the main component of a small copy is attached at its root to another hyperbolic component exactly when the last letter of the copy is satellite, since the satellites of a hyperbolic component are the images of those of the main cardioid under its tuning map~\cite[Remark~6.4 and Theorem~8.2]{Mil00}.
\item\label{fact:quarter} The parameter $1/4$ lies in no small copy: it lies on the main cardioid and is none of the points at which the satellite copies are attached to it, so it lies in no prime copy~\cite[Theorem~43.17]{LyuBook}, while by~(\ref{fact:words}) every small copy lies in a prime one.
\end{enumerate}

Let $N$ be $M$ or a small copy, with main component $H$. For each rational number $t\notin\mathbb Z$ there is one point of $\partial H$ of internal angle $t$, where the multiplier of the attracting cycle of $H$ becomes $e^{2\pi it}$. Another hyperbolic component is attached to $H$ at this point, and it is the main component of a small copy $N'\subset N$, the satellite copy of $N$ at $t$. A \emph{satellite nest} is a sequence $N_0\supset N_1\supset N_2\supset\cdots$ in which $N_0$ is $M$ or a small copy of $M$, and $N_j$ is the satellite copy of $N_{j-1}$ at a nonzero rational number $t_j\in(-1/2,1/2]$, its \emph{rotation number}, whose denominator we write $q_j\ge2$, as in our paper on unbounded denominators~\cite[\S1]{JasSat}.

\needspace{6\baselineskip}
\begin{lemma}\label{lem:levels}
Let $c\in M$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\alph*]
\item\label{lev:prefix} If two small copies contain $c$, the word of one is an initial segment of the word of the other. There are letters $\tau_1,\tau_2,\dots$, finitely or infinitely many, such that the levels of $c$ are the copies $C_j=\tau_1\circ\cdots\circ\tau_j(M)$, $j\ge1$, and $C_{j-1}\supsetneq C_j$. If there are infinitely many levels, then $p_j\to\infty$.
\item\label{lev:satellite} If the level $C_j$ is satellite, then it is the satellite copy of $C_{j-1}$ at a nonzero rational number $t_j\in(-1/2,1/2]$, and $p_j=q_jp_{j-1}$, where $q_j$ is the denominator of $t_j$.
\item\label{lev:period} If $d_j$ is the period of the prime small copy $\tau_j(M)$, then $p_j=d_jp_{j-1}$ for all $j\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(\ref{lev:prefix}) Let $\tau_1,\dots,\tau_n$ and $\sigma_1,\dots,\sigma_m$ be the words of two small copies that contain $c$. The prime copies $\tau_1(M)$ and $\sigma_1(M)$ contain $c$, so they are nested by~(\ref{fact:words}), hence equal, as both are prime, and $\tau_1=\sigma_1$ by the uniqueness in~(\ref{fact:words}). Repeating this with $\tau_1^{-1}(c)$ and the remaining words gives the claim on words. As an initial segment of the word of a level is the word of a copy that contains this level, the words of the levels are the initial segments of one word. A small copy of period $p$ is determined by its center, a root of $c\mapsto f_c^p(0)$, so only finitely many have period at most a given number, and $p_j\to\infty$.

(\ref{lev:satellite}) By~(\ref{fact:satellite}) the letter $\tau_j$ is satellite, so $\tau_j(M)$ is the satellite copy of $M$ at a nonzero rational number $t_j\in(-1/2,1/2]$, which is the claim for $j=1$. For $j\ge2$ the tuning map of $C_{j-1}$ is $\sigma=\tau_1\circ\cdots\circ\tau_{j-1}$~\cite[Theorem~8.2]{Mil00}, and it maps the satellite copy of $M$ at $t_j$ onto the satellite copy of $C_{j-1}$ at $t_j$~\cite[Lemma~2.8]{JasSat}, which is therefore $\sigma(\tau_j(M))=C_j$. The satellite of a hyperbolic component of period $n$ at a rational number with denominator $q$ has period $qn$~\cite[Remark~6.4]{Mil00}, so $p_j=q_jp_{j-1}$.

(\ref{lev:period}) For $j=1$ this holds, as $p_0=1$. We compute the periods at the center $a=\tau_1\circ\cdots\circ\tau_j(0)$ of $C_j$, since at the root of $C_j$ the last return need not be quadratic-like. Straightening the renormalization of $f_a$ that belongs to $\tau_1(M)$ gives the center $\tau_2\circ\cdots\circ\tau_j(0)$ of the remaining word, and so does every successive straightening. So the renormalization of $f_a$ that belongs to $C_j$ is the composition of those that belong to the letters $\tau_1(M),\dots,\tau_j(M)$, in this order~\cite[\S5.2]{Lyu99}. The first $j-1$ of them give the return $f_a^{p_{j-1}}$ near $0$, and the last one is the $d_j$th iterate of this return. So $p_j=d_jp_{j-1}$.
\end{proof}

\begin{lemma}\label{lem:cases}
Every $c\in M$ falls under exactly one of the cases~\ref{case:finite}--\ref{case:unbounded}. Let $c$ be infinitely renormalizable, with finitely many primitive levels, and let $C_r$ be the last of them, or $C_0=M$ if there is none. Then $N_j=C_{r+j}$, $j\ge0$, is a satellite nest whose denominators are $q_{r+j}=p_{r+j}/p_{r+j-1}$, and $c$ is of bounded type exactly when these denominators are bounded.
\end{lemma}

\begin{proof}
By their definition the cases exclude each other and cover $M$. Each $C_j$ with $j>r$ is satellite, so the claim on the nest is \cref{lem:levels}(\ref{lev:satellite}). The relative periods $p_j/p_{j-1}$ with $j\le r$ are finitely many, so they do not affect boundedness.
\end{proof}

\section{The results used}\label{sec:statements}

We say that $M$ is locally connected at $c$ if $c$ has arbitrarily small connected neighborhoods in $M$.

\needspace{5\baselineskip}
\subsection{Finitely many levels, or infinitely many primitive ones (cases 1 and 2)}
\begin{theorem}[Yoccoz~\cite{Hub93}]\label{thm:yoccoz}
The Mandelbrot set is locally connected at every parameter that is not infinitely renormalizable.
\end{theorem}

A quadratic polynomial with infinitely many renormalizations in the sense of~\cite[Theorem~III]{Hub93} has infinitely many simple ones~\cite[Theorem~8.4]{McM94}, each giving a small copy of the corresponding period containing the parameter~\cite[\S2.2.4]{DL26}.
So a parameter with finitely many levels is not infinitely renormalizable in the sense of~\cite{Hub93}, and \cref{thm:yoccoz} applies to it.

\begin{theorem}[{\cite[Corollary~1.2]{JasA}}]\label{thm:primitive}
Let $c\in M$ be infinitely renormalizable, with infinitely many primitive levels. Then the small copies of $M$ containing $c$ shrink to $c$, and $M$ is locally connected at $c$.
\end{theorem}

In \cref{sec:area} we use the comparison of sizes on which this rests. For a hyperbolic component $H$ let $c_H$ be its center and $s_H$ its conformal radius at $c_H$, so that $D(c_H,s_H/4)\subset H$ by Koebe's quarter theorem. If $H$ is the main component of a primitive small copy $N$, then
\begin{equation}\label{eq:primitive}
D(c_H,s_H/4)\subset H\subset N\subset D(c_H,C_{\mathrm{pr}}s_H)
\end{equation}
with an absolute constant $C_{\mathrm{pr}}\ge1$~\cite[Theorem~1.1]{JasA}.

\subsection{Satellite nests with unbounded denominators (case 4)}

\begin{theorem}[{\cite[Theorem~1.1]{JasSat}}]\label{thm:satellite}
Let $N_0\supset N_1\supset\cdots$ be a satellite nest with unbounded denominators. Then the diameters of the copies $N_j$ tend to $0$, and $M$ is locally connected at the parameter where they intersect.
\end{theorem}

For a nest that starts from $M$ there are bounds for the copies $N_j$ at the records, and \cref{sec:area} uses them. The denominator $q_j$ with $j\ge2$ is a \emph{record} if $q_j>q_i$ for $1\le i<j$; we start at $j=2$ so that the main component of $N_{j-1}$ is a \emph{satellite component}, a hyperbolic component attached at its root to another.

\needspace{6\baselineskip}
\begin{theorem}[{\cite[Theorems~1.2 and~1.3]{JasSat}}]\label{thm:records}
There are absolute constants $0<\theta<1$, $C$ and $p_*$ with the following property. Let $M=N_0\supset N_1\supset\cdots$ be a satellite nest with rotation numbers $t_i$ and denominators $q_i$, let $q=q_j$ be a record with $q\ge p_*$, and let $H$ be the main component of $N_{j-1}$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\alph*]
\item\label{rec:disk} If $q_{j-1}<q^\theta$ or $|t_j|>q^{-\theta}$, then $N_j$ lies in the closed disk of radius $q^{-1/5}s_H$ about the root of $N_j$.
\item\label{rec:mult} If $q_{j-1}\ge q^\theta$ and $|t_j|\le q^{-\theta}$, then the diameter of $N_j$ is at most $Cs_H/\lfloor q^{\theta/2}\rfloor$.
\end{enumerate}
\end{theorem}

There is also an absolute constant $C_{\mathrm{sat}}\ge1$ such that
\begin{equation}\label{eq:satellite}
\overline H\subset\overline D(c_H,C_{\mathrm{sat}}s_H)
\end{equation}
for every satellite component $H$~\cite[Lemma~2.2(a)]{JasSat}.

\subsection{Bounded type (case 3)}
Let $f$ be a quadratic-like map. As for $f_c$ in \cref{sec:cases}, a simple renormalization of $f$ of period $p>1$ is a quadratic-like restriction of $f^p$ about the critical point with connected filled Julia set whose images under $f$ are pairwise disjoint or touch at their $\beta$-fixed points; Dudko and Lyubich then call $f$ DH renormalizable~\cite[\S2.2.3]{DL26}. All restrictions of this kind with the same $p$ represent the same germ~\cite[\S2.2.3]{DL26}. If $f$ has simple renormalizations of infinitely many periods, let $u_1<u_2<\cdots$ be these periods, put $u_0=1$, and let $f^{(n)}$ be the renormalization of period $u_n$. Then $f$ is \emph{Feigenbaum of type $b$} if $u_n/u_{n-1}\le b$ for all $n\ge1$~\cite[\S2.2.5]{DL26}. A parameter $c$ is Feigenbaum if $f_c$ is Feigenbaum of some type; the Feigenbaum point, where the period-doubling nest of \cref{fig:nests}(3) shrinks, is one, with $u_n=2^n$. We write $\operatorname{mod}f$ for the modulus of the fundamental annulus of a quadratic-like map $f$.

\needspace{8\baselineskip}
\begin{theorem}[{\cite[Theorems~A and~B]{DL26}}]\label{thm:DL}
For every integer $b\ge2$ there is $\mu_b>0$, and for every $\nu>0$ there is an integer $n_0(b,\nu)$, with the following property. If $f$ is a Feigenbaum quadratic-like map of type $b$ with $\operatorname{mod}f\ge\nu$, then its renormalizations $f^{(n)}$ can be represented by quadratic-like maps with $\operatorname{mod}f^{(n)}\ge\mu_b$ for all $n\ge n_0(b,\nu)$. The Mandelbrot set is locally connected at every Feigenbaum parameter.
\end{theorem}

The first statement says that $f$ has a~priori beau bounds in the sense of~\cite[\S2.2.5]{DL26}. Every polynomial $f_c$ with $c\in M$ has quadratic-like restrictions of arbitrarily large modulus. So if $f=f_c$ is Feigenbaum of type $b$, then $\operatorname{mod}f^{(n)}\ge\mu_b$ for all $n\ge n_b$, where $n_b=n_0(b,1)$ depends only on $b$.

\section{Proof of local connectivity}\label{sec:proof}

\subsection{Two lemmas}

\begin{lemma}\label{lem:rootcycle}
Let $c$ be infinitely renormalizable. Then $c$ is the root of none of its levels, and every cycle of $f_c$ is repelling.
\end{lemma}

\begin{proof}
Let $j\ge1$ and let $\tau=\tau_1\circ\cdots\circ\tau_j$ be the tuning map of $C_j$, whose root is $\tau(1/4)$. If $c=\tau(1/4)$, then, as $c$ also lies in $C_{j+1}=\tau(\tau_{j+1}(M))$ and $\tau$ is injective, $1/4$ lies in the small copy $\tau_{j+1}(M)$, contrary to~(\ref{fact:quarter}).

Let $f=f_c$, let $j\ge1$, and let $\tau$ be the tuning map of $C_j$. Then $c=\tau(a)$ with $a\in M\setminus\{1/4\}$, since $c$ is not the root $\tau(1/4)$ of $C_j$. As $\tau$ is a simple tuning in the sense of our paper on primitive copies~\cite[Definition~B.1]{JasA}, the map $f^{p_j}$ has a quadratic-like restriction about $0$ with connected filled Julia set, so $f^{p_j}$ is renormalizable in the sense of~\cite[\S7.1]{McM94}. Hence every non-repelling cycle of $f$ has period divisible by $p_j$~\cite[Theorem~7.4]{McM94}. As $p_j\to\infty$ by \cref{lem:levels}(\ref{lev:prefix}), $f$ has no such cycle.
\end{proof}

\needspace{6\baselineskip}
\begin{lemma}\label{lem:type}
Let $c$ be infinitely renormalizable, with $p_j/p_{j-1}\le b$ for all $j\ge1$ and an integer $b\ge2$. Then $f_c$ is Feigenbaum of type $b$, and for every $j\ge n_b$ the renormalization of $f_c$ of period $p_j$ is represented by a quadratic-like map of modulus at least $\mu_b$.
\end{lemma}

\begin{proof}
By \cref{lem:rootcycle} the parameter $c$ is the root of none of its levels, so $f_c$ has a simple renormalization of period $p_j$ for every $j\ge1$~\cite[\S5.2]{Lyu99}. Conversely, a simple renormalization of $f_c$ of period $u$ gives a small copy of period $u$ that contains $c$~\cite[\S2.2.4]{DL26}, which is a level of $c$. So the periods $u_1<u_2<\cdots$ of \cref{sec:statements} are the periods $p_1<p_2<\cdots$ of the levels: $u_n=p_n$ and $f_c^{(n)}$ is the renormalization of period $p_n$ for all $n\ge1$. Hence $u_n/u_{n-1}=p_n/p_{n-1}\le b$, which proves the first claim, and the second follows from \cref{thm:DL}.
\end{proof}

\subsection{Proof of the theorem}
Let $c\in M$. By \cref{lem:cases} it falls under one of the cases~\ref{case:finite}--\ref{case:unbounded}, and we show that $M$ is locally connected at $c$ in each of them. In case~\ref{case:finite} this is \cref{thm:yoccoz}, and in case~\ref{case:primitive} it is \cref{thm:primitive}. In case~\ref{case:bounded} the parameter $c$ is Feigenbaum by \cref{lem:type}, and \cref{thm:DL} applies. In case~\ref{case:unbounded} the satellite nest $N_j=C_{r+j}$ of \cref{lem:cases} has unbounded denominators. By \cref{thm:satellite} the diameters of the $N_j$ tend to $0$, so $c$ is the parameter where they intersect, and $M$ is locally connected at $c$.

So every point of $M$ has arbitrarily small connected neighborhoods in $M$. This proves \cref{thm:mlc}. \qed

\subsection{The levels shrink}
Lyubich's book states the following as a consequence of local connectivity~\cite[Theorems~47.12 and~47.13]{LyuBook}; \cref{sec:boundedtype} uses it to give every infinite sequence of tunings by small copies of bounded period exactly one parameter.

\needspace{6\baselineskip}
\begin{proposition}\label{prop:shrink}
Let $c$ be infinitely renormalizable. Then $\bigcap_jC_j=\{c\}$.
\end{proposition}

\begin{proof}
The levels are compact, nested and contain $c$, so it suffices that a subsequence of them shrinks to $c$. As $c$ is infinitely renormalizable, it falls under case~\ref{case:primitive}, \ref{case:bounded} or~\ref{case:unbounded}. In case~\ref{case:primitive} the levels shrink to $c$ by \cref{thm:primitive}, and in case~\ref{case:unbounded} the diameters of the levels $N_j=C_{r+j}$, $j\ge1$, of \cref{lem:cases} tend to $0$ by \cref{thm:satellite}. In case~\ref{case:bounded}, $f_c$ is Feigenbaum of type $b$ for a bound $b\ge2$ of the relative periods, by \cref{lem:type}, and $c$ is the intersection of the small copies of $M$ that belong to the renormalizations of $f_c$~\cite[\S1.2]{DL26}. These copies are the levels of $c$, by the proof of \cref{lem:type}.
\end{proof}

In particular every sequence $N_1\supsetneq N_2\supsetneq\cdots$ of small copies of $M$ shrinks to a point: the $N_k$ have a common point $c$, they are infinitely many small copies that contain $c$, hence levels of $c$, and as they are nested, $\bigcap_kN_k=\bigcap_jC_j=\{c\}$.

\section{The area of the boundary}\label{sec:area}

We prove \cref{thm:area}. In cases~\ref{case:primitive} and~\ref{case:unbounded} the disks are the disks $D(c_H,s_H/4)$ of the main components $H$ of levels, which the comparisons of sizes of \cref{sec:statements} place near $c$, and a quasiconformal extension of a tuning map carries them when primitive levels come before the satellite ones. At bounded type they come from the unstable disks of the renormalization operator. A number $\kappa>0$ is \emph{admissible} at $c\in M$ if there are radii $R_i\to0$ such that each disk $D(c,R_i)$ contains a disk of radius $\kappa R_i$ that lies in a hyperbolic component of $M$ (\cref{fig:disks}), so that $\partial M$ is porous at $c$. The disks $D(c_H,s_H/4)$ are contained in the components $H$, so they are pairwise disjoint, and they lie in $\overline D(0,2)$, which contains $M$. Hence
\begin{equation}\label{eq:sum}
\sum_Hs_H^2\le64,
\end{equation}
and $s_H\to0$ along every sequence of distinct hyperbolic components of $M$.

\subsection{Quasiconformal images of disks}
In case~\ref{case:unbounded} with primitive levels and at bounded type we find the disks near a point $x$ in another plane, and a quasiconformal map that takes $x$ to $c$ carries them to the parameter plane.

\needspace{8\baselineskip}
\begin{lemma}\label{lem:qc}
For all $K\ge1$ and $A\ge1$ there is a number $L_K(A)\ge1$ with the following property. Let $V$ be a round disk, let $V'$ be the concentric disk of half the radius, and let $F\colon V\to\mathbb C$ be a $K$-quasiconformal embedding. Let $x\in V'$ and $\overline D(a,t)\subset V'$ with $0<|x-a|\le At$, and put $d=|F(a)-F(x)|$. Then $d>0$ and
\[
D\bigl(F(a),d/L_K(A)\bigr)\subset F(D(a,t))\cap D(F(x),2d).
\]
\end{lemma}

\begin{proof}
A $K$-quasiconformal map is $\eta$-quasisymmetric on every disk $B$ with $2B$ in its domain, with a homeomorphism $\eta\colon[0,\infty)\to[0,\infty)$ that depends only on $K$~\cite[Corollary~3.4 and Remark~5.14(1)]{Kos09}. As $2V'=V$, the restriction of $F$ to $V'$ is $\eta$-quasisymmetric: if $u,v,w\in V'$ and $|u-w|\le s|v-w|$, then $|F(u)-F(w)|\le\eta(s)|F(v)-F(w)|$. Since $|x-a|\le A|y-a|$ for $y\in\partial D(a,t)$, this gives $|F(x)-F(a)|\le L_K(A)|F(y)-F(a)|$ for all $y\in\partial D(a,t)$, with $L_K(A)=\max\{1,\eta(A)\}$.

As $F$ is injective, $d>0$. The curve $F(\partial D(a,t))$ is the boundary of $F(D(a,t))$, and it has distance at least $d/L_K(A)$ from $F(a)$. So $F(D(a,t))$ contains $D(F(a),d/L_K(A))$, and the points of this disk have distance less than $2d$ from $F(x)$.
\end{proof}

\subsection{Infinitely many primitive levels}

\begin{proposition}\label{prop:primitive}
Let $c$ be infinitely renormalizable, with infinitely many primitive levels. Then $\kappa=1/(4(C_{\mathrm{pr}}+1))$ is admissible at $c$, where $C_{\mathrm{pr}}$ is the absolute constant of~\eqref{eq:primitive}.
\end{proposition}

\begin{proof}
Let $H$ be the main component of a primitive level $N$ of $c$. By~\eqref{eq:primitive} the point $c\in N$ has distance less than $C_{\mathrm{pr}}s_H$ from $c_H$, and $D(c_H,s_H/4)\subset H$. So $D(c,R)$ with $R=(C_{\mathrm{pr}}+1)s_H$ contains the disk $D(c_H,s_H/4)$ of radius $\kappa R$. Distinct levels have distinct main components, so $R\to0$ along the primitive levels by~\eqref{eq:sum}.
\end{proof}

\subsection{Satellite levels with unbounded denominators}

\begin{proposition}\label{prop:unbounded}
Let $c$ be in case~\ref{case:unbounded}.
\begin{enumerate}[label=\textup{(\alph*)},ref=\alph*]
\item\label{un:absolute} If $c$ has no primitive levels, then $\kappa=1/(4(C_{\mathrm{sat}}+2))$ is admissible at $c$, where $C_{\mathrm{sat}}$ is the absolute constant of~\eqref{eq:satellite}.
\item\label{un:prefix} If $c$ has primitive levels and $N$ is the last of them, then there is an admissible $\kappa$ at $c$ that depends only on $N$.
\end{enumerate}
\end{proposition}

\begin{proof}
(\ref{un:absolute}) By \cref{lem:levels}(\ref{lev:satellite}), $M$ and the levels of $c$ form a satellite nest $M=N_0\supset N_1\supset\cdots$, whose denominators $q_j=p_j/p_{j-1}$ are unbounded. So there are infinitely many records, and they tend to infinity. Let $q=q_j$ be a record, let $H$ be the main component of $N_{j-1}$, which is a satellite component, as $j\ge2$, and let $z\in\partial H$ be the root of $N_j$. With the constants of \cref{thm:records}, which are absolute, let $q\ge p_*$ be so large that $C\le\lfloor q^{\theta/2}\rfloor$. One of the two parts of that theorem applies, as their hypotheses are complementary. Under part~(\ref{rec:disk}) the copy $N_j$ lies in the closed disk of radius $q^{-1/5}s_H\le s_H$ about $z$. Under part~(\ref{rec:mult}) its diameter is at most $s_H$, and it contains $z$. So in both cases $N_j\subset\overline D(z,s_H)$, and as $|z-c_H|\le C_{\mathrm{sat}}s_H$ by~\eqref{eq:satellite}, the whole level lies in $\overline D(c_H,(C_{\mathrm{sat}}+1)s_H)$. As $c\in N_j$,
\begin{equation}\label{eq:parent}
|c-c_H|\le(C_{\mathrm{sat}}+1)s_H.
\end{equation}
The disk $D(c,R)$ with $R=(C_{\mathrm{sat}}+2)s_H$ contains $D(c_H,s_H/4)\subset H$, a disk of radius $\kappa R$. The components $H$ for different records are distinct, so $s_H\to0$ along the records by~\eqref{eq:sum}.

(\ref{un:prefix}) Let $N=C_r=\tau_1\circ\cdots\circ\tau_r(M)$, with the letters $\tau_j$ of $c$, and let $\tau=\tau_1\circ\cdots\circ\tau_r$ be its tuning map. The point $x=\tau^{-1}(c)$ lies in the copies $\tau_{r+1}\circ\cdots\circ\tau_{r+j}(M)$, $j\ge1$, and by \cref{lem:levels}(\ref{lev:prefix}) these are its levels. They are satellite by~(\ref{fact:satellite}), and by \cref{lem:levels}(\ref{lev:period}) their relative periods are those of $c$ from $r+1$ on. So $x$ is in case~\ref{case:unbounded} and has no primitive levels, and~\eqref{eq:parent} holds for $x$ and infinitely many satellite components $H$ with $s_H\to0$.

By a theorem of Lyubich the homeomorphism $\tau^{-1}\colon N\to M$ extends to a quasiconformal homeomorphism from a neighborhood of $N$ onto a neighborhood of $M$~\cite[Theorem~5.5 and its proof]{Lyu99}, since $N$ is primitive. For a satellite copy there is no such extension across its root, where the copy, unlike $M$, has no cusp~\cite[Remark~1 after Proposition~7.5]{Lyu99}. We fix such an extension for each primitive copy $N$. Let $F$ be its inverse, so that $F=\tau$ on $M$, and let $K$ be a bound for its dilatation. Let $V$ be a disk about $x$ on which $F$ is defined. When $s_H$ is small, $x$ and $\overline D(c_H,s_H/4)$ lie in the concentric disk of half the radius. The center $c_H$ differs from $x$, as every cycle of $f_x$ is repelling by \cref{lem:rootcycle}. So \cref{lem:qc} applies with $a=c_H$, $t=s_H/4$ and $A=4(C_{\mathrm{sat}}+1)$. With $d=|\tau(c_H)-c|$ it gives a disk of radius $d/L_K(A)$ that lies in $D(c,2d)$ and in $\tau(D(c_H,s_H/4))\subset\tau(H)$.

The set $\tau(H)$ is a hyperbolic component of $M$: the tuning map $\tau_H$ of $H$ takes the main cardioid to $H$, and $\tau\circ\tau_H$ is the tuning map of the copy $\tau(\tau_H(M))$, so it takes the main cardioid to the main component of this copy~\cite[\S8 and Theorem~8.2]{Mil00}. By continuity $d\to0$ as $s_H\to0$. So $\kappa=1/(2L_K(A))$ is admissible at $c$, and it depends only on $N$.
\end{proof}

\subsection{Bounded type}\label{sec:boundedtype}

\begin{proposition}\label{prop:bounded}
For every integer $b\ge2$ there is a number $\kappa_b>0$ that depends only on $b$ with the following property. If $c$ is infinitely renormalizable with $p_j/p_{j-1}\le b$ for all $j\ge1$, then for every sufficiently small $r>0$ the disk $D(c,r)$ contains a disk of radius $\kappa_br$ that lies in a hyperbolic component of $M$. In particular $\kappa_b$ is admissible at $c$.
\end{proposition}

The proof of \cref{prop:bounded} works in the unstable disks of the renormalization operator. In Lyubich's theory of the renormalization operator of bounded type~\cite{Lyu99}, these disks are transverse to the hybrid classes. The disks of maps with an attracting cycle that we find in them are round in the coordinates of the unstable disks, and their radii are bounded below in proportion to their distances from the germs of the horseshoe at which the unstable disks are centered.

Lyubich's hairiness theorem~\cite[Theorem~7.1 and \S9.2]{Lyu99}, with the bounds of \cref{thm:DL}, says that the magnifications of $M$ about the parameters of \cref{prop:bounded} converge to the plane, so at small scales about them no disk of definite relative size lies outside $M$; the disks of \cref{prop:bounded} lie in $M$. Dudko and Lyubich deduce from their bounds that $M$ is self-similar over these parameters~\cite[\S1.2, Theorem~D]{DL26}: the straightening $\tau_1^{-1}$ of the first level $C_1$ of such a $c$, which takes each level $C_{n+1}$ onto the $n$th level of $\tau_1^{-1}(c)$, is $C^{1+\delta}$-conformal at $c$, with uniform constants, that is, $\tau_1^{-1}(u)=\tau_1^{-1}(c)+\lambda(u-c)\bigl(1+O(|u-c|^\delta)\bigr)$ for $u\in C_1$ near $c$, with some $\lambda\ne0$~\cite[\S7.2]{Lyu99}. This is a statement at $c$ about one level at a time. To obtain disks at every scale from it, one has to compose any number of these maps and bound the distortion of the compositions, which needs a uniform rate at which the levels shrink. This rate comes from the uniform hyperbolicity of the renormalization operator~\cite[Theorem~8.4]{Lyu99}. Even with it, the compositions are maps of the copies only, controlled at each scale up to a relative error that is bounded but not small, with a constant that is not quantified, and such an error can swallow a disk in a hyperbolic component of smaller relative size. So we work in the unstable disks of the operator, where its inverse branches are univalent and the straightening is uniformly quasiconformal~\cite[Theorem~8.8(iv)]{Lyu99}. Lyubich's comparison of a copy with the inner radius of its main component~\cite[Proposition~6.4]{Lyu00} does not apply, as it asks for quasiconformal extensions of the straightenings~\cite[\S1]{Lyu00} that satellite copies do not have (proof of \cref{prop:unbounded}(\ref{un:prefix})). We fix $b$ and choose all objects below once for $b$, so the constants depend only on $b$.

\emph{Sequences of letters.} Let $\mathcal A$ be the set of the tuning maps of the prime small copies of period at most $b$. It is not empty, since $b\ge2$, and it is finite, since centers of period $p$ are roots of $c\mapsto f_c^p(0)$. The copies are pairwise disjoint by~(\ref{fact:words}). Lyubich states his horseshoe and unstable manifold theorems for any finite family of disjoint small copies~\cite[\S8.1]{Lyu99}: for a satellite copy the renormalization operator is defined off the root~\cite[\S5.2]{Lyu99}, and the complex setting is covered once a~priori bounds are assumed~\cite[\S1.5]{Lyu99}, in the form of the assumption of~\cite[Lemma~8.1]{Lyu99}, which we verify below from~\cite{DL26}. For a sequence $\omega=(\omega_0,\omega_1,\dots)$ in $\mathcal A$ the copies $\omega_0\circ\cdots\circ\omega_{j-1}(M)$, $j\ge1$, are compact and nested. By \cref{lem:levels}(\ref{lev:prefix}) they are the levels of each of their common points, so by \cref{prop:shrink} they have exactly one common point, which we denote by $c(\omega)$. By \cref{lem:levels}(\ref{lev:period}) the relative period $p_j/p_{j-1}$ is the period of the $j$th letter. So the parameters of \cref{prop:bounded} are the points $c(\omega)$.

\emph{Germs.} Lyubich works in the space $\mathcal{QG}$ of germs of quadratic-like maps, normalized by $f(z)=c+z^2+O(z^3)$ at $0$. For a topological disk $V\ni0$ with piecewise smooth boundary let $B_V$ be the space of the functions with this normalization that are analytic in $V$ and continuous on $\overline V$, with the sup norm. If $f$ is quadratic-like on $V$, then the functions in $B_V$ close to $f$ define germs in $\mathcal{QG}$. Indeed, for a disk $V^*$ with $\overline V\cup\{f(0)\}\subset V^*\Subset f(V)$, every sufficiently close $g\in B_V$ is quadratic-like as a map $g^{-1}(V^*)\cap V\to V^*$. The sets of germs obtained in this way are called Banach slices, and they give $\mathcal{QG}$ its topology and its analytic structure~\cite[\S4.1]{Lyu99}. For a germ $f$ we extend the notation $\operatorname{mod}f$ of \cref{sec:statements} to the supremum of the moduli of the quadratic-like maps that represent it~\cite[\S3.1]{Lyu99}.

Let $\mathcal C\subset\mathcal{QG}$ be the set of germs with connected Julia set. These are regular points of $\mathcal{QG}$, at which there is a tangent space~\cite[\S4.1]{Lyu99}. A germ in $\mathcal C$ determines its filled Julia set. Its straightening $\chi(f)$ is the parameter in $M$ of the quadratic polynomial that is hybrid equivalent to $f$, which exists and is unique by the straightening theorem of Douady and Hubbard~\cite[Chapter~I, Theorem~1]{DH85}, \cite[Theorem~3.9]{Lyu99}, and the map $\chi\colon\mathcal C\to M$ is continuous~\cite[proof of Theorem~4.13]{Lyu99}. The level sets of $\chi$ are the hybrid classes. They are complex submanifolds of codimension one, and the quadratic family is transverse to them~\cite[Theorem~4.11]{Lyu99}.

Let $\mathcal R$ be the renormalization operator of the family of copies $\omega_0(M)$, $\omega_0\in\mathcal A$. It is defined at the germs $f\in\mathcal C$ for which $\chi(f)$ lies in one of these copies and is not its root, and there $\chi(\mathcal Rf)=\omega_0^{-1}(\chi(f))$~\cite[(5.2)]{Lyu99}. In every Banach slice that contains such a germ, $\mathcal R$ extends to an analytic map on a neighborhood of the germ. The extension takes a germ $f$ to the germ of the restriction of an iterate $f^p$ to a disk $U$ for which $f^i(U)$, $0\le i<p$, lies in the domain of $f$, up to an affine change of coordinate, and the extensions in different slices agree~\cite[\S5.3 and Lemma~5.2]{Lyu99}.

We call a germ in $\mathcal{QG}$ \emph{attracting} if it is represented by a quadratic-like map with an attracting cycle. The basin of the cycle contains the critical point, so an attracting germ lies in $\mathcal C$. The following facts are standard for polynomials; we check them for germs.

\needspace{6\baselineskip}
\begin{lemma}\label{lem:attracting}
Attracting germs have the following properties.
\begin{enumerate}[label=\textup{(\alph*)},ref=\alph*]
\item\label{at:open} The attracting germs form an open subset of $\mathcal{QG}$.
\item\label{at:chi} If $f\in\mathcal C$, then $f$ is attracting if and only if the polynomial with the parameter $\chi(f)$ has an attracting cycle.
\item\label{at:back} If the analytic extension of $\mathcal R$ is defined at $f$ and $\mathcal Rf$ is attracting, then $f$ is attracting.
\end{enumerate}
\end{lemma}

\begin{proof}
(\ref{at:open}) A subset of $\mathcal{QG}$ is open if its intersections with the Banach slices are open~\cite[\S4.1 and Appendix~2]{Lyu99}. Let $f$ be attracting, with a cycle of period $l$, and let $g$ be close to $f$ in the sup norm on $V$. The points of the cycle are simple zeros of $f^l(z)-z$, since the multiplier is not $1$, so by Rouch\'e's theorem $g^l(z)-z$ has a zero near each of them in $V$, and by Cauchy's estimate the multiplier there is close to that of $f$. So $g$ has an attracting cycle in $V$. It lies in the quadratic-like domain $g^{-1}(V^*)\cap V$ of $g$, since each of its points maps into $V\subset V^*$, and $g$ is attracting.

(\ref{at:chi}) A hybrid equivalence between $f$ and the polynomial is conformal in the interior of the filled Julia set, which contains every attracting cycle, so it preserves the multipliers of attracting cycles in both directions.

(\ref{at:back}) Up to an affine change of coordinate, $\mathcal Rf$ is represented by a restriction of $f^p$ as above. A periodic point of $f^p$ is a periodic point of $f$, and the multiplier of its cycle under $f^p$ is a power, with a positive integer exponent, of the multiplier of its cycle under $f$. So if the multiplier under $f^p$ has modulus less than $1$, then so has the multiplier under $f$. The $f$-orbit of the attracting cycle of the restriction lies in $\bigcup_{0\le i<p} f^i(U)\subset V$, so it is a cycle of the quadratic-like restriction of $f$, and $f$ is attracting.
\end{proof}

\emph{Lyubich's assumption.} Dudko and Lyubich state the uniform hyperbolicity below as a consequence of their bounds~\cite[Theorem~C]{DL26}. We also use Lyubich's unstable disks and his uniform bound for the dilatation of the straightening on them~\cite[Theorem~8.8]{Lyu99}, which he proves under the following assumption, so we verify it. Lyubich assumes that there is a $\nu>0$ such that every sequence $\omega=(\omega_0,\omega_1,\dots)$ in $\mathcal A$ is the combinatorial type of an infinitely renormalizable germ $f$ with $\operatorname{mod}\mathcal R^nf\ge\nu$ for all $n\ge0$~\cite[Lemma~8.1]{Lyu99}. That $\omega$ is the \emph{combinatorial type} of $f$ means that $\chi(\mathcal R^nf)\in\omega_n(M)$ for all $n\ge0$; this is the combinatorial type of~\cite[\S5.5]{Lyu99}, and for $f=f_c$ it is the sequence of the letters of $c$. Let $\mu_b$ and $n_b$ be as in \cref{thm:DL} and after it. Put $n_b$ letters of $\mathcal A$ in front of $\omega$. Let $\tau_1,\tau_2,\dots$ be the new sequence and $c'$ its parameter. By \cref{lem:rootcycle} the point $c'$ is the root of none of its levels $\tau_1\circ\cdots\circ\tau_m(M)$, so $(\tau_1\circ\cdots\circ\tau_m)^{-1}(c')$ lies in $\tau_{m+1}(M)$ and is not its root. By induction, $\mathcal R^mf_{c'}$ is defined for every $m\ge1$, and it straightens to $(\tau_1\circ\cdots\circ\tau_m)^{-1}(c')$. So the germ $f=\mathcal R^{n_b}f_{c'}$ has the combinatorial type $\omega$. The germ $\mathcal R^mf_{c'}$ is the renormalization of $f_{c'}$ that belongs to the $m$th level of $c'$~\cite[\S5.2]{Lyu99}, of period $p_m$, and by \cref{lem:type} its modulus is at least $\mu_b$ for all $m\ge n_b$. Since $\mathcal R^nf=\mathcal R^{n+n_b}f_{c'}$, we have $\operatorname{mod}\mathcal R^nf\ge\mu_b$ for all $n\ge0$. So the assumption holds with $\nu=\mu_b$.

\emph{The horseshoe.} Let $\Sigma$ be the compact space of two-sided sequences $\omega=(\omega_i)_{i\in\mathbb Z}$ in $\mathcal A$, and let $\sigma$ be the shift, $(\sigma\omega)_i=\omega_{i+1}$. By~\cite[Lemma~8.1 and its proof]{Lyu99} there are germs $f_\omega\in\mathcal C$, $\omega\in\Sigma$, that depend continuously on $\omega$, with $\mathcal Rf_\omega=f_{\sigma\omega}$ and $\operatorname{mod}f_\omega\ge\mu_b$, such that $f_\omega$ has the combinatorial type $(\omega_0,\omega_1,\dots)$. So $\chi(f_\omega)=\omega_0\circ\cdots\circ\omega_{j-1}(\chi(f_{\sigma^j\omega}))$ for all $j\ge1$, and therefore
\[
\chi(f_\omega)=c(\omega_0,\omega_1,\dots).
\]
These germs form the \emph{renormalization horseshoe} of~\cite[\S8.1]{Lyu99}. The operator is uniformly hyperbolic on these germs. The tangent space of $\mathcal{QG}$ at $f_\omega$ is the sum of the tangent space of the hybrid class of $f_\omega$ and a line $E_\omega$, the unstable line, which depends continuously on $\omega$ and is expanded by the differential of $\mathcal R$~\cite[Theorem~8.4]{Lyu99}.

\emph{Unstable disks.} In the proof of~\cite[Theorem~8.8]{Lyu99} Lyubich constructs, for an iterate $\mathcal R^\ell$ with $\ell$ large and a small $\delta>0$, both fixed there, a family of analytic disks $W_\omega\subset\mathcal{QG}$, $\omega\in\Sigma$. Each $W_\omega$ passes through $f_\omega$ and lies in a Banach space that contains $f_\omega$. Properties (\ref{W:transverse})--(\ref{W:contract}) below are~\cite[Theorem~8.8(i)--(iii)]{Lyu99}, which its proof gives for these disks and $\mathcal R^\ell$. Here $W_\omega$ is the graph of an analytic map over the disk of radius $\delta$ in the line $E_\omega$, which depends continuously on $\omega$~\cite[Lemma~8.6]{Lyu99}, and these graphs form a continuous family in the topology of germs~\cite[Theorem~8.8 and its proof; for the topology, proof of Lemma~8.7]{Lyu99}. Property~(\ref{W:cont}) is this continuity written in the coordinate of $E_\omega$, with a vector of norm~$1$ in $E_\omega$ chosen continuously in $\omega$ near each point of~$\Sigma$, which the continuity of the lines $E_\omega$ allows. The disks have the following properties.
\begin{enumerate}[label=\textup{(U\arabic*)},ref=U\arabic*]
\item\label{W:transverse} The disk $W_\omega$ is tangent to $E_\omega$ at $f_\omega$, so it is transverse to the hybrid class of $f_\omega$.
\item\label{W:branch} We have $W_{\sigma^\ell\omega}\subset\mathcal R^\ell W_\omega$, and $\mathcal R^\ell$ has a univalent inverse branch $W_{\sigma^\ell\omega}\to W_\omega$ that takes $f_{\sigma^\ell\omega}$ to $f_\omega$.
\item\label{W:contract} For each $\omega$ the compositions $W_{\sigma^{n\ell}\omega}\to W_\omega$ of $n$ such branches converge uniformly to $f_\omega$ as $n\to\infty$.
\item\label{W:cont} The disks form a continuous family, that is, every point of $\Sigma$ has a neighborhood $Z$ with injective analytic maps $\gamma_\omega\colon\mathbb D\to W_\omega$, $\omega\in Z$, such that $\gamma_\omega(0)=f_\omega$ and the germ $\gamma_\omega(z)$ depends continuously on $(\omega,z)\in Z\times\mathbb D$.
\end{enumerate}
The projection of $W_\omega$ to $E_\omega$ along the tangent space of the hybrid class is a conformal map onto the disk of radius $\delta$~\cite[(9.1)]{Lyu99}. We identify this disk with $\mathbb D$ by a linear map and get a conformal isomorphism $\pi_\omega\colon W_\omega\to\mathbb D$ with $\pi_\omega(f_\omega)=0$. We do not ask that $\pi_\omega$ depend continuously on $\omega$. The maps $\gamma_\omega$ of~(\ref{W:cont}) do, and in the proof of \cref{lem:disk} they carry a disk of attracting germs from one sequence to nearby sequences, while the inverse branches are written in the coordinates $\pi_\omega$, which map all of $W_\omega$ onto $\mathbb D$. In these coordinates the composition of $n$ branches in~(\ref{W:contract}) is a univalent map $G_{\omega,n}\colon\mathbb D\to\mathbb D$ with $G_{\omega,n}(0)=0$, and for fixed $\omega$ these maps tend to $0$ uniformly on $\mathbb D$ as $n\to\infty$. By \cref{lem:attracting}(\ref{at:back}), applied $n\ell$ times,
\begin{equation}\label{eq:back}
\text{if the germ }\pi_{\sigma^{n\ell}\omega}^{-1}(z)\text{ is attracting, then so is }\pi_\omega^{-1}(G_{\omega,n}(z)).
\end{equation}

\emph{Straightening on one disk.} Let $\omega\in\Sigma$ and $c=\chi(f_\omega)$. The hybrid class of $f_\omega$ is connected and contains $f_c$, the disk $W_\omega$ is transverse to it by~(\ref{W:transverse}) and so is the quadratic family~\cite[Theorem~4.11]{Lyu99}, and in suitable Banach slices, near each germ in $\mathcal C$, the hybrid classes extend to a foliation whose leaves through germs outside $\mathcal C$ do not meet $\mathcal C$~\cite[Lemma~4.17 and Theorem~4.18]{Lyu99}. Following the leaves along a path from $f_\omega$ to $f_c$ in the hybrid class gives a holonomy from a neighborhood of $f_\omega$ in $W_\omega$ onto a neighborhood of $f_c$ in the quadratic family, a composition of finitely many local holonomies, each preserving $\mathcal C$ and its complement. Its restriction to $\mathcal C$ is the straightening $\chi$ and is locally the restriction of a quasiconformal map~\cite[Theorem~4.19 and Corollary~4.20]{Lyu99}, and it takes germs outside $\mathcal C$ to parameters outside $M$. The dilatation is bounded independently of $\omega$: the disks $W_\omega$ lie in the local unstable manifolds of the operator, and the straightenings from these manifolds are uniformly $K$-quasiconformal~\cite[Theorem~8.8(iv)]{Lyu99}, so near each point they have quasiconformal extensions~\cite[\S4.10]{Lyu99} of dilatation at most a number $K_b$ that depends only on $b$. We use this at $f_\omega$, in the coordinate $\pi_\omega$ of the disk. So for every $\omega$ there is a $K_b$-quasiconformal embedding $F_\omega$ of a neighborhood of $0$ in $\mathbb D$ into $\mathbb C$ with $F_\omega(0)=c$ that agrees with $\chi$ on the germs in $\mathcal C$: $F_\omega(z)=\chi(\pi_\omega^{-1}(z))$ whenever $\pi_\omega^{-1}(z)\in\mathcal C$. The neighborhood may depend on $\omega$, since for each $\omega$ the compositions of inverse branches in~(\ref{W:contract}) contract $\mathbb D$ into it, and the numbers $L_{K_b}(\cdot)$ of \cref{lem:qc} do not depend on the disk $V$. Conversely, if $u\in M$ is close to $c$, then $u=F_\omega(z)$ with $\pi_\omega^{-1}(z)\in\mathcal C$, since the holonomy takes a neighborhood of $0$ onto a neighborhood of $c$, and germs outside $\mathcal C$ to parameters outside $M$.

\needspace{6\baselineskip}
\begin{lemma}\label{lem:disk}
Let $\omega^0\in\Sigma$, and let $Z$ and $\gamma_\omega$ be as in property~(\ref{W:cont}) of the disks for $\omega^0$. There are a neighborhood $Z'\subset Z$ of $\omega^0$ and a closed disk $\overline D(\alpha,\varrho)\subset D(0,1/2)$ that does not contain $0$ such that the germ $\gamma_\omega(z)$ is attracting for all $\omega\in Z'$ and $z\in\overline D(\alpha,\varrho)$.
\end{lemma}

\begin{proof}
Let $c=\chi(f_{\omega^0})$. The levels of $c$ shrink to $c$, so $c$ is the limit of their centers, and it is none of them, since every cycle of $f_c$ is repelling by \cref{lem:rootcycle}. Every $u\in M$ close to $c$ is $F_{\omega^0}(z)$ with $\pi_{\omega^0}^{-1}(z)\in\mathcal C$, as shown before the lemma. So a center close to $c$ is $F_{\omega^0}(z)$ with $z\ne0$ close to $0$ and $\pi_{\omega^0}^{-1}(z)\in\mathcal C$. This germ is attracting by \cref{lem:attracting}(\ref{at:chi}), and it is $\gamma_{\omega^0}(\alpha)$ for some $\alpha\ne0$ near $0$, since $\pi_{\omega^0}\circ\gamma_{\omega^0}$ is an injective holomorphic map of $\mathbb D$ into $\mathbb D$ that fixes $0$, whose image contains a neighborhood of $0$. So there is an $\alpha$ with $0<|\alpha|<1/2$ for which $\gamma_{\omega^0}(\alpha)$ is attracting. By \cref{lem:attracting}(\ref{at:open}) and property~(\ref{W:cont}) of the disks the pairs $(\omega,z)\in Z\times\mathbb D$ for which $\gamma_\omega(z)$ is attracting form an open set. So there are a closed disk $\overline D(\alpha,\varrho)\subset D(0,1/2)$ that does not contain $0$ and, as this disk is compact, a neighborhood $Z'\subset Z$ of $\omega^0$ such that $\gamma_\omega(z)$ is attracting for all $\omega\in Z'$ and $z\in\overline D(\alpha,\varrho)$.
\end{proof}

\begin{proof}[Proof of \cref{prop:bounded}]
Let $S=\sigma^\ell$, the shift by $\ell$ letters.

\emph{Choice of disks.} For each $\omega^0\in\Sigma$, property~(\ref{W:cont}) and \cref{lem:disk} give a neighborhood $Z'$ of $\omega^0$, maps $\gamma_\omega$, $\omega\in Z'$, as in~(\ref{W:cont}), and a closed disk in $D(0,1/2)$ that does not contain $0$, such that $\gamma_\omega(z)$ is attracting for all $\omega\in Z'$ and all $z$ in this disk. As $\Sigma$ is compact and totally disconnected, it is the union of finitely many disjoint open and closed pieces, each inside one of the neighborhoods $Z'$; on each piece we keep the maps $\gamma_\omega$ and the disk of its neighborhood. This gives for every $\omega\in\Sigma$ a map $\gamma_\omega$ of~(\ref{W:cont}) and a disk $\overline D(\alpha_\omega,\varrho_\omega)$. The pieces are open, so $\gamma_\omega(z)$ depends continuously on $(\omega,z)\in\Sigma\times\mathbb D$. There are finitely many disks, and none of them contains $0$, so the least distance $m$ of their centers from $0$ is positive and the largest ratio $\Theta$ of this distance to the radius is finite:
\[
m=\min_\omega|\alpha_\omega|>0,\qquad \Theta=\max_\omega|\alpha_\omega|/\varrho_\omega<\infty.
\]

\emph{The maps $h_\omega$.} Let $B_\omega\colon W_{S\omega}\to W_\omega$ be the branch of~(\ref{W:branch}). Its image is open and contains $f_\omega$, and on this image $\mathcal R^\ell$ is the inverse of $B_\omega$. As $\mathcal R^\ell f_\omega=f_{S\omega}$, it follows that
\[
h_\omega=\gamma_{S\omega}^{-1}\circ\mathcal R^\ell\circ\gamma_\omega
\]
is conformal near $0$, with $h_\omega(0)=0$, and that $B_\omega\circ\gamma_{S\omega}\circ h_\omega=\gamma_\omega$ near $0$. We claim that $|h_\omega'(0)|\le U$ for all $\omega\in\Sigma$, with some $U\ge1$ that depends only on $b$. This bound makes consecutive scales comparable below, so that the disks found at a sequence of scales tending to $0$ give a disk in a hyperbolic component at every small scale. Its proof is a compactness argument, which bounds $|h_\omega'(0)|$ for $\omega$ near each $\omega^0\in\Sigma$ and then, as finitely many such neighborhoods cover $\Sigma$, gives $U$; near $\omega^0$ the work is to bound one coefficient at $0$ of the germs $\mathcal R^\ell(\gamma_\omega(z))$, uniformly for $\omega$ near $\omega^0$ and $z$ in one disk about $0$, which we do by writing $\mathcal R^\ell$ explicitly as a rescaled iterate.

Let $P_j(g)$ be the coefficient of $w^j$ in $g(w)$ at $0$. These functionals are continuous and analytic on each Banach slice by Cauchy's formula. At a germ in $\mathcal C$ the tangent vectors are analytic functions near the filled Julia set~\cite[\S4.1]{Lyu99}, which is connected and contains $0$. So a tangent vector whose coefficients at $0$ all vanish is $0$, and the $P_j$ separate tangent vectors at such a germ. Applying $P_j$ to $\gamma_{S\omega}\circ h_\omega=\mathcal R^\ell\circ\gamma_\omega$ and differentiating at $0$ gives
\[
h_\omega'(0)=\frac{(P_j\circ\mathcal R^\ell\circ\gamma_\omega)'(0)}{(P_j\circ\gamma_{S\omega})'(0)}
\]
whenever the denominator is not $0$.

We fix $\omega^0\in\Sigma$. The map $\pi_{S\omega^0}$ is the restriction to the graph $W_{S\omega^0}$ of a continuous affine map, the projection to $E_{S\omega^0}$ along the tangent space of the hybrid class followed by a linear map, and it is a bijection onto $\mathbb D$. As $\gamma_{S\omega^0}$ is injective and analytic, $\pi_{S\omega^0}\circ\gamma_{S\omega^0}$ is an injective holomorphic map of $\mathbb D$ into $\mathbb D$, so its derivative at $0$ is not $0$. Hence the derivative of $\gamma_{S\omega^0}$ at $0$ is a nonzero tangent vector at $f_{S\omega^0}\in\mathcal C$, and we may choose $j$ with $(P_j\circ\gamma_{S\omega^0})'(0)\ne0$. The function $(\omega,z)\mapsto P_j(\gamma_{S\omega}(z))$ is continuous on $\Sigma\times\mathbb D$ and analytic in $z$. By Cauchy's formula on a fixed circle in $\mathbb D$, its derivative in $z$ at $0$ is continuous in $\omega$. So $|(P_j\circ\gamma_{S\omega})'(0)|$ is bounded away from zero for $\omega$ near $\omega^0$.

The functions $P_j\circ\mathcal R^\ell\circ\gamma_\omega$ are analytic on all of $\mathbb D$, since the construction of the graphs for this iterate makes $\mathcal R^\ell$ analytic on all of $W_\omega$~\cite[\S8.4, property~W3, and the proof of Theorem~8.8]{Lyu99}. We show that for $\omega$ near $\omega^0$ they are bounded by one number on one disk about $0$. If they were not, there would be $\omega^i\in\Sigma$ and $z_i\in\mathbb D$, $i\ge1$, with $\omega^i\to\omega^0$ and $z_i\to0$, such that the germs $g_i=\gamma_{\omega^i}(z_i)$ satisfy $|P_j(\mathcal R^\ell g_i)|\to\infty$. By the continuity of the maps $\gamma_\omega$, $g_i\to\gamma_{\omega^0}(0)=f_{\omega^0}$. For large $i$ the first $\ell$ letters of $\omega^i$ are those of $\omega^0$, so that near $g_i$ the operator $\mathcal R^\ell$ is the analytic extension of the same $\ell$ renormalizations as at $f_{\omega^0}$, and we keep only these $i$. Let $p$ be the product of the periods of these $\ell$ letters.

Each renormalization keeps the critical point at $0$, so its change of coordinate is linear: it takes a germ $g$ to $w\mapsto s\,g^d(w/s)$, where $d$ is the period of the letter, as $d_j$ in \cref{lem:levels}(\ref{lev:period}), and $s=P_2(g^d)$ is the one scaling that restores the coefficient $1$ of $w^2$~\cite[\S5.3 and Lemma~5.2]{Lyu99}. By induction on the number of renormalizations, the scalings multiply and so do the periods. So $\mathcal R^\ell g_i(w)=\lambda_i\,g_i^p(w/\lambda_i)$, where $\lambda_i$ is the product of the $\ell$ scalings. As $\mathcal R^\ell g_i$ is normalized, comparing the coefficients of $w^2$ gives $\lambda_i=P_2(g_i^p)$. Hence
\[
P_j(\mathcal R^\ell g_i)=\lambda_i^{1-j}P_j(g_i^p).
\]

The sequence $g_i$ converges in $\mathcal{QG}$, so it lies in finitely many Banach slices, and in each of them the subsequence it contains converges in the sup norm~\cite[\S4.1 and Lemma~11.6]{Lyu99}. The limit in each slice is a representative $f$ of $f_{\omega^0}$, and the points $0,f(0),\dots,f^{p-1}(0)$ lie in the domain of the slice, as they lie in the filled Julia set. So there is a closed disk $\overline D$ about $0$ with $f^k(\overline D)$ in this domain for $0\le k<p$, and as $g_i\to f$ uniformly on the domain, induction on $k$ gives $g_i^k\to f^k$ uniformly on $\overline D$ for $k\le p$, along the subsequence. By Cauchy's formula the coefficients of $g_i^p$ at $0$ converge to those of $f^p$. In particular $\lambda_i\to P_2(f^p)$, and this limit is not $0$: up to a linear change of coordinate, $\mathcal R^\ell f_{\omega^0}$ is represented by a quadratic-like restriction of $f^p$ to a disk about $0$, and such a restriction has local degree two at $0$. So $P_j(\mathcal R^\ell g_i)=\lambda_i^{1-j}P_j(g_i^p)$ converges along each of the finitely many subsequences. Hence it is bounded, contrary to the choice of the $\omega^i$ and $z_i$.

So the bound holds, and by Cauchy's estimate on this disk the derivatives $(P_j\circ\mathcal R^\ell\circ\gamma_\omega)'(0)$ are bounded for $\omega$ near $\omega^0$. With the lower bound for the denominator, this bounds $|h_\omega'(0)|$ for $\omega$ near $\omega^0$. As $\Sigma$ is compact, finitely many such neighborhoods cover it, and this gives $U$.

\emph{Consecutive scales.} We extend the sequence of letters of $c$ to a two-sided sequence $\omega\in\Sigma$ by any letters of $\mathcal A$ at the negative indices. Then $\chi(f_\omega)=c(\omega_0,\omega_1,\dots)=c$, so $F=F_\omega$ satisfies $F(0)=c$. For $n\ge1$ put
\[
\Phi_n=G_{\omega,n}\circ\pi_{S^n\omega}\circ\gamma_{S^n\omega},\qquad y_n=\Phi_n(\alpha_{S^n\omega}).
\]
The maps $\Phi_n$ are univalent on $\mathbb D$ and fix $0$, and they tend uniformly to $0$ by~(\ref{W:contract}). Near $0$ we have $B_{S^n\omega}\circ\gamma_{S^{n+1}\omega}\circ h_{S^n\omega}=\gamma_{S^n\omega}$, and
\[
G_{\omega,n+1}=G_{\omega,n}\circ\pi_{S^n\omega}\circ B_{S^n\omega}\circ\pi_{S^{n+1}\omega}^{-1},
\]
so $\Phi_{n+1}\circ h_{S^n\omega}=\Phi_n$ near $0$. Hence $\Phi_n'(0)=\Phi_{n+1}'(0)\,h_{S^n\omega}'(0)$, and $|\Phi_n'(0)|\le U|\Phi_{n+1}'(0)|$.

The disk $D(0,|\alpha_{S^n\omega}|)$ lies in $\mathbb D$ and has $\alpha_{S^n\omega}$ on its boundary, and $\Phi_n$ is univalent on $\mathbb D$, so $y_n$ lies on the boundary of the image of this disk. By Koebe's quarter theorem this image contains the disk about $0$ of radius $|\Phi_n'(0)|\,|\alpha_{S^n\omega}|/4\ge m|\Phi_n'(0)|/4$. By Koebe's growth theorem $|\Phi_n(z)|\le|\Phi_n'(0)|\,|z|/(1-|z|)^2$, and at $z=\alpha_{S^n\omega}$, where $|z|<1/2$, the right side is at most $2|\Phi_n'(0)|$. Thus
\[
\frac m4|\Phi_n'(0)|\le|y_n|\le2|\Phi_n'(0)|,
\]
and with the bound for $\Phi_n'(0)$ we get $0<|y_n|\le Q|y_{n+1}|$ with $Q=8U/m$.

We restrict $F$ to a round disk $V$ about $0$ in its domain, let $V'$ be the concentric disk of half the radius, and choose $k$ so that $\Phi_n(\mathbb D)\subset V'$ for all $n\ge k$. For $n\ge k$ put $d_n=|F(y_n)-c|$. It is positive, as $F$ is injective, $F(0)=c$ and $y_n\ne0$. It tends to $0$, as $y_n\to0$ and $F$ is continuous.

Let $n\ge k$. We apply \cref{lem:qc} to $F$, the point $y_n$ and the disk $\overline D(0,|y_{n+1}|)$, with $Q$ in the role of $A$. This disk lies in $V'$, as $V'$ is a round disk about $0$ that contains $y_{n+1}$, and $0<|y_n|\le Q|y_{n+1}|$. The lemma gives $D(c,d_n/L_{K_b}(Q))\subset F(D(0,|y_{n+1}|))$. As $F$ is injective, this image does not contain $F(y_{n+1})$, so $d_n\le L_{K_b}(Q)\,d_{n+1}$.

Next we apply \cref{lem:qc} to the $K_b$-quasiconformal embedding $F\circ\Phi_n$ of $\mathbb D$, with $x=0$, $a=\alpha_{S^n\omega}$, $t=\varrho_{S^n\omega}$ and $\Theta$ in the role of $A$. Here $\overline D(a,t)\subset D(0,1/2)$ and $0<|a|\le\Theta t$ by the choice of disks, and the distance from $F(\Phi_n(0))=c$ to $F(\Phi_n(a))=F(y_n)$ is $d_n$. The lemma gives
\[
D\bigl(F(y_n),d_n/L_{K_b}(\Theta)\bigr)\subset F(\Phi_n(D(a,t)))\cap D(c,2d_n).
\]
For $u\in D(a,t)$ the germ $\gamma_{S^n\omega}(u)$ is attracting, by the choice of disks. By~\eqref{eq:back}, applied to $z=\pi_{S^n\omega}(\gamma_{S^n\omega}(u))$, so is $\pi_\omega^{-1}(\Phi_n(u))$. This germ lies in $\mathcal C$ and straightens to $F(\Phi_n(u))$, which is therefore a hyperbolic parameter in $M$ by \cref{lem:attracting}(\ref{at:chi}). The set $F(\Phi_n(D(a,t)))$ is connected and hence lies in one hyperbolic component.

Let $0<r<2d_k$. As $d_n\to0$, there is a least $n\ge k$ with $2d_n\le r$. Then $n>k$, and
\[
2d_n\le r<2d_{n-1}\le2L_{K_b}(Q)\,d_n.
\]
So $D(c,r)$ contains $D(c,2d_n)$, and with it the disk $D(F(y_n),d_n/L_{K_b}(\Theta))$, which lies in a hyperbolic component and has radius at least $\kappa_br$, where $\kappa_b=1/(2L_{K_b}(Q)L_{K_b}(\Theta))$. Thus $\kappa_b$ works, since $K_b$, $Q$ and $\Theta$ depend only on $b$.
\end{proof}

\begin{corollary}\label{cor:dimension}
For each integer $b\ge2$, the set $E_b$ of infinitely renormalizable parameters with $p_j/p_{j-1}\le b$ for all $j\ge1$ has Hausdorff dimension less than~$2$.
\end{corollary}

\begin{proof}
We use porosity in the sense of~\cite[\S2]{JJKRRS10}. For $A\subset\mathbb C$, $x\in\mathbb C$ and $r>0$ let $\operatorname{por}(A,x,r)$ be the supremum of the numbers $\varrho\ge0$ for which there is a closed disk $\overline D(y,\varrho r)$ that misses $A$ with $\varrho r+|x-y|\le r$, and call $A$ \emph{$\varrho$-porous} if $\liminf_{r\downarrow0}\operatorname{por}(A,x,r)\ge\varrho$ for every $x\in A$; the scale below which the holes occur may depend on $x$. Let $c\in E_b$. By \cref{prop:bounded} there is $r_c>0$ such that for $0<r<r_c$ the disk $D(c,r)$ contains a disk $D(y,\kappa_br)$ that lies in a hyperbolic component, so that $|c-y|+\kappa_br\le r$. By \cref{lem:rootcycle} every cycle of $f_{c'}$ is repelling for $c'\in E_b$, so this disk misses $E_b$. For $0<\varrho<\kappa_b$ the closed disk $\overline D(y,\varrho r)$ therefore misses $E_b$, and $\varrho r+|c-y|<r$. Hence $\operatorname{por}(E_b,c,r)\ge\kappa_b$ for $0<r<r_c$, and $E_b$ is $\kappa_b$-porous. Lebesgue measure on $\mathbb C$ is $2$-regular, so the packing dimension of $E_b$ is at most $2-\kappa_b^2/C_{\mathrm{por}}$, with an absolute constant $C_{\mathrm{por}}>0$, by~\cite[Theorem~4.7]{JJKRRS10}, and the Hausdorff dimension is at most the packing dimension.
\end{proof}

\subsection{Proof of the theorem on area}
\begin{proof}[Proof of \cref{thm:area}]
Let $c$ be infinitely renormalizable. If infinitely many levels of $c$ are primitive, there is an absolute admissible $\kappa$ by \cref{prop:primitive}. If $c$ is of bounded type, \cref{prop:bounded} gives the third statement, and hence also an admissible constant depending only on a bound for the relative periods. In the remaining case $c$ is in case~\ref{case:unbounded}. Then there is an absolute admissible $\kappa$ if all levels are satellite, and otherwise there is one that depends only on the last primitive level, by \cref{prop:unbounded}. This proves the second statement of the theorem.

A hyperbolic component is open and contained in $M$, so it is disjoint from $\partial M$. Let $c\in\partial M$ be infinitely renormalizable, with $\kappa$ and $R_i$ as in the theorem. Then $\partial M$ fills at most the share $1-\kappa^2<1$ of the area of $D(c,R_i)$ for every $i$, so $c$ is not a point of density of $\partial M$. By the Lebesgue density theorem, almost every point of the compact set $\partial M$ is a point of density of it. So the infinitely renormalizable parameters in $\partial M$ form a set of zero area.

The other parameters in $\partial M$ form a set of zero area by a theorem of Shishikura~\cite[\S3, Theorem~4]{Shi95}, proved in~\cite[Theorem~F and Appendix~B]{AM05}. Shishikura also allows renormalizations that are not simple, but, as for the theorem of Yoccoz in \cref{sec:statements}, a parameter that is not infinitely renormalizable in our sense is not infinitely renormalizable in his.
\end{proof}

\begin{proof}[Proof of \cref{cor:ae}]
Parameters outside $M$ are hyperbolic. Since $M$ is locally connected, every component of the interior of $M$ is hyperbolic~\cite[Expos\'e~XXII]{DH84}. So every parameter that is not hyperbolic lies in $\partial M$, which has empty interior, and the hyperbolic parameters are dense. By \cref{thm:area}, $\partial M$ has zero area.
\end{proof}

\section{Consequences of local connectivity}\label{sec:consequences}

We derive the statements listed in \cref{sec:intro} from \cref{thm:mlc}, and some further consequences of it and of \cref{cor:ae}. As $M$ is locally connected, the fiber of every $c\in M$ in the sense of Schleicher is $\{c\}$~\cite[Corollary~3.6]{Sch04}.

\emph{Interior components.} The fiber of a point in a non-hyperbolic component of the interior of $M$ contains the closure of that component~\cite[Proposition~3.3]{Sch04}. So there are no such components, and every component of the interior of $M$ is hyperbolic.

\emph{Invariant line fields.} If $f_c$ has an invariant line field on its Julia set, then $c$ lies in a non-hyperbolic component of the interior of $M$~\cite[Theorem~4.9]{McM94}. There are no such components.

\emph{Rational laminations.} Let $c,c'\in M$ have the same rational lamination, and let all cycles of $f_c$ be repelling. If $H$ is a hyperbolic component of period $n$, then every point of the closure of $H$ other than the root has a cycle of period $n$ with a multiplier of modulus at most $1$~\cite[Theorem~6.5]{Mil00}, and at the root there is a parabolic cycle~\cite[Lemma~6.3]{Mil00}. So $c$ does not lie in the closure of a hyperbolic component. The set of parameters in $M$ with the rational lamination of $c$, its combinatorial class, is then the fiber of $c$~\cite[Definition~7.3 and Proposition~7.4]{Sch04}, so $c'=c$: the parameter $c$ is \emph{combinatorially rigid}.

\emph{Parameter rays and the pinched disk.} Since every fiber is a point, all parameter rays land, all impressions are points, and the landing point $\gamma(\theta)$ of the ray of angle $\theta$ depends continuously on $\theta$~\cite[Proposition~3.5]{Sch04}. So the inverse of the Riemann map of the complement of $M$ extends continuously to the circle by $e^{2\pi i\theta}\mapsto\gamma(\theta)$, $\partial M$ is homeomorphic to the quotient of the circle by the relation $\gamma(\theta)=\gamma(\theta')$~\cite[\S9.4.1]{LyuBook}, and $M$, a locally connected continuum, is arcwise connected and locally arcwise connected~\cite[Lemmas~16.3 and~16.4]{Mil90}.

Thurston's quadratic minor lamination~\cite{Thu09} describes this quotient without reference to $M$. In the quotient of the plane by this lamination, the image of the closed unit disk is the \emph{combinatorial model} of $M$, described by Thurston and by Douady~\cite{Dou93}, \cite[\S38.10]{LyuBook}. Since $M$ is locally connected, a homeomorphism of the plane takes $M$ onto it~\cite[Theorem~47.13]{LyuBook}. This is the pinched disk, and $\partial M$ corresponds to the image of the circle in it.

\emph{Computability.} By \cref{cor:ae} and a theorem of Hertling~\cite[Theorem~13]{Her05}, the two-sided distance function of $M$, the distance to $M$ outside $M$ and minus the distance to $\mathbb C\setminus M$ inside it, is computable in the sense of computable analysis, so $M$ is a computable compact set. So is $\partial M$, as the distance to $\partial M$ is the absolute value of this function. This answers, in that sense, a question that goes back to Penrose; in the Blum--Shub--Smale model of computation $M$ is not decidable~\cite[\S1]{Her05}. By \cref{cor:ae} and Braverman's theorem that the Julia set of a hyperbolic polynomial is computable in polynomial time~\cite{Bra05}, for almost every $c\in\mathbb C$ the Julia set of $f_c$ is computable in polynomial time by an algorithm given $c$ as an oracle, with constants that depend on~$c$, which answers a question of Dudko and Yampolsky; they proved it for almost every real~$c$~\cite[Question~2 and Main Theorem]{DY18}.

\emph{Decorations.} A decoration of a small copy $N$ is a component of $M\setminus N$ other than the one that contains the main cardioid, and it is forward if it is attached to $N$ at the image of $-2$ under the tuning map onto~$N$. For every $\varepsilon>0$, among the non-forward decorations of all small copies of $M$ only finitely many have diameter at least~$\varepsilon$, by \cref{thm:mlc} and Dudko's deduction from local connectivity~\cite[Theorem~5.7.2]{Dud12}. This answers a question of Yoccoz, stated as~\cite[Conjecture~5.7.1]{Dud12}.

\section{Earlier results}\label{sec:history}

At the parameters that are not infinitely renormalizable the two theorems are due to Yoccoz~\cite{Hub93} and to Shishikura, whose theorem is proved in~\cite{AM05}. The following work concerns the other parameters.

Lyubich proved a~priori bounds, and the local connectivity of $M$, at the infinitely renormalizable parameters that satisfy his secondary limbs condition and are of sufficiently big type~\cite{Lyu97}, and that the parameters whose letters all have big height form a set of zero area~\cite[Proposition~6.4 and example~(a) on p.~199]{Lyu00}.

Jiang proved local connectivity at the points of a set of infinitely renormalizable parameters that is dense in $\partial M$~\cite{Jia95}. Kahn proved a~priori bounds for infinitely renormalizable quadratic polynomials of bounded primitive type, and with them local connectivity of $M$ at these parameters~\cite{Kah06}. Kahn and Lyubich proved a~priori bounds, and local connectivity of $M$, under the decoration condition~\cite{KL08} and under the molecule condition~\cite{KLmol}. Kahn, Kapiamba and Lyubich proved local connectivity of $M$ at every infinitely renormalizable parameter whose combinatorics belongs to a parabolically bounded family of prime primitive types~\cite{KKL26}. Kahn and Lyubich proved a~priori bounds for the elephant eyes, another class of primitive types~\cite{KL26}, and outlined local connectivity there~\cite[\S8]{KL26}. Levin proved local connectivity under a growth condition on the rotation numbers of renormalizations that may be primitive or satellite~\cite[Theorem~1]{Le11b}.

For satellite nests, Dudko and Lyubich proved that $M$ is locally connected at certain infinitely renormalizable parameters of bounded satellite type near the main cardioid, by pacman renormalization~\cite{DL23}, before they treated all parameters of bounded type~\cite{DL26}. Cheraghi and Shishikura proved that the copies shrink exponentially, and that $M$ is locally connected at their limit, for satellite nests from $M$ whose rotation numbers satisfy a quadratic growth condition on their modified continued fractions~\cite[Theorem~D]{CS15}. Levin proved that $M$ is locally connected at the limit point of a satellite nest with $q_j\to\infty$ and $\limsup_j|t_j|^{1/q_{j-1}}<1$~\cite[Theorem~2(1)]{Le11b}, and under another growth condition~\cite[Theorem~1]{Lev14}. For $t_j=\pm1/q_j$, Redkin proved that the copies shrink, and that $M$ is locally connected at their intersection, if $q_j\to\infty$ and $q_{j+1}\ge q_j$ for all large $j$~\cite[Theorem~A and Corollary~2.6]{Red26b}.

Levin's form of the Pommerenke--Levin--Yoccoz inequality for polynomial-like maps has the dilatation of the straightening in place of the period~\cite[Theorem~4(a)]{Lev91}, and near the main cardioid Kapiamba proved an optimal form of the inequality~\cite[Theorems~1.3 and~1.4]{Kap25}.

\needspace{9\baselineskip}
\section{Questions}\label{sec:notcovered}

\emph{Porosity.} For $c$ in a dense $G_\delta$ subset of $\partial M$ and every $\kappa>0$, there are arbitrarily small $r>0$ for which every disk of radius $\kappa r$ in $D(c,r)$ meets $\partial M$. Indeed, the boundary points with holes of definite relative size at every sufficiently small scale form a countable union of closed uniformly porous sets, each of Hausdorff dimension less than~$2$~\cite[Theorem~4.7]{JJKRRS10}, while every nonempty relatively open subset of $\partial M$ has dimension~$2$~\cite[Theorem~A]{Shi98}. At every infinitely renormalizable $c$, \cref{thm:area} gives disks of radius $\kappa r$ in $D(c,r)$ disjoint from $\partial M$ along a sequence of radii tending to zero, and at bounded type it gives such disks at every sufficiently small radius. At which infinitely renormalizable parameters of unbounded type are there such disks at every sufficiently small radius, for some $\kappa>0$? Dudko conjectures that every parameter of the main molecule of $M$ has substantial hyperbolic components at all scales~\cite[\S3]{Dud25}. At the parameters of bounded type in the main molecule, \cref{thm:area} gives one precise form of this, as its disks lie in hyperbolic components.

\emph{Hyperbolic components.} Dudko also conjectures that, with constants independent of the component, the closure of every hyperbolic component is a quasiconformal disk or a quasiconformal filled cardioid, and its diameter is comparable to that of its copy~\cite[Conjecture~1.2]{Dud25}. For primitive components the diameter clause follows from~\eqref{eq:primitive}, and the rest of the conjecture is open.

\emph{Dimension.} What is the Hausdorff dimension of the set of infinitely renormalizable parameters? By \cref{thm:area} it has zero area, as it lies in $\partial M$ (\cref{sec:intro}), and its dimension is at least~$1$~\cite{Lyu98}; see \cite[\S6.1, Remark~(2)]{Lyu00}. The sets $E_b$ of \cref{cor:dimension} have Hausdorff dimension less than~$2$, but the bound $2-\kappa_b^2/C_{\mathrm{por}}$ depends on~$b$ and is not known to stay below a fixed number less than~$2$. Is the Hausdorff dimension of $\bigcup_{b\ge2} E_b$, the set of all complex Feigenbaum parameters, less than~$2$? Avila and Lyubich raise this question in~\cite[\S1.2.2]{AL22}.

\emph{Julia sets.} In cases~\ref{case:primitive} and~\ref{case:bounded} the Julia set of $f_c$ is locally connected, by our paper on primitive copies~\cite[Corollary~1.5]{JasA} and by Dudko and Lyubich~\cite{DL26}, respectively, and so is the Julia set of every real quadratic polynomial with connected Julia set~\cite[p.~187]{Lyu97}, \cite{LY97,LvS98}, while Levin constructs parameters in case~\ref{case:unbounded} at which $M$ is locally connected and the Julia set is not~\cite[Theorem~2]{Le11b}. Which Julia sets are locally connected in case~\ref{case:unbounded}?

\emph{Higher degrees.} For $d\ge3$ the connectedness locus of $z^d+c$ is locally connected at the parameters that are not infinitely renormalizable and have only repelling cycles, by Avila, Kahn, Lyubich and Shen~\cite{AKLS09}, and our paper on the Multibrot sets~\cite[Corollary~1.2]{JasDeg} proves that it is locally connected at the parameters that lie in infinitely many primitive small copies. Is it locally connected at the parameters whose levels are satellite from some level on, with unbounded relative periods?

\emph{Area of Julia sets.} For which $c\in\partial M$ does the Julia set of $f_c$ have positive area? There are such parameters by Buff and Ch\'eritat~\cite{BC12} and, among Feigenbaum quadratic polynomials, by Avila and Lyubich~\cite{AL22} and, at satellite parameters of bounded type, by Dudko and Lyubich~\cite[Theorem~1.1]{DL23}. By \cref{cor:ae} the Julia set has zero area for almost every $c$, since that of a hyperbolic polynomial has zero area~\cite[\S3.4]{McM94}.

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
The AI models Claude Fable~5.2 (Anthropic) and GPT-6.3 Astra (OpenAI) were used throughout the research, checking and writing of this work. The author takes full responsibility for its content.

\subsection*{Versions}
First versions of this series of papers were posted on December 18 and 19, 2026.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\bibliographystyle{amsalpha}
\bibliography{refs}

\end{document}